\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{figblue}{RGB}{26,75,132}
\definecolor{figred}{RGB}{178,38,52}
\definecolor{figteal}{RGB}{18,122,108}
\definecolor{figamber}{RGB}{192,120,16}
\definecolor{figslate}{RGB}{88,98,110}
\usepackage[hidelinks,pdfencoding=auto,pdfauthor={Balázs Pozsgay},pdftitle={Quasilocal boundary charges from open-chain transfer matrices}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\id}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\C}{\mathbb C}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{(#1\,|\,#2)}
\newcommand{\norm}[1]{\lVert #1\rVert}
\numberwithin{equation}{section}
\title{Quasilocal boundary charges from open-chain transfer matrices}
\author{Bal\'azs Pozsgay\\[2pt]
 \small MTA-ELTE \textquotedblleft Momentum\textquotedblright{} Integrable Quantum Dynamics Research Group\\
 \small ELTE E\"otv\"os Lor\'and University, Budapest, Hungary}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Open integrable spin chains can support conserved operators localized near their ends. A celebrated example is Fendley's strong zero mode in the XYZ chain, which is odd under spin reversal. Recently, Prosen discovered a different, spin-rotation invariant boundary mode in the isotropic XXX chain with a perturbed boundary bond, constructed directly as a matrix product operator. We place both classes of boundary modes within a common open-chain transfer-matrix framework. For the XXX Hamiltonian, we identify the continuous-time (Hamiltonian) limit of Prosen's MPO with a partial derivative of a fusion product. By rescaling the charge and adding a scalar multiple of the identity, we obtain a conserved orthogonal projector. We extend the projector construction to an integrable two-impurity XXX exchange triangle (and construct a localized charge for any fixed number of boundary impurity spins), and we construct an even projector for an XXZ chain with a modified end bond. In the easy-axis regime where the two charges coexist, they distinguish two orthogonal bound states in the one-magnon sector: the even projector selects the impurity-bound magnon, while the sign of the odd strong zero mode detects the ordinary boundary magnon.
\end{abstract}

\medskip
{\small\tableofcontents}
\medskip

\section{Introduction}\label{sec:intro}

The logarithmic derivative of an open-chain transfer matrix at its regular point generates the local Hamiltonian as a sum of interaction densities across the chain. A complementary problem is to extract from the same commuting family a conserved observable whose weight remains exponentially concentrated near one boundary. Such a charge can retain information about boundary excitations under unitary time evolution. We construct these operators directly from the transfer matrix and determine their spectra and spatial decay. Throughout this paper we work on the half-chain with its infinite-temperature product trace, which probes boundary sectors occupying a finite fraction of the many-body Hilbert space.

Two spin-$1/2$ examples illustrate the range of boundary charges that arise. Fendley's strong zero mode of the ordered XYZ chain is odd under global spin reversal and pairs states of opposite parity \cite{Fendley}. In easy-axis XXZ, Vernier, Yeh, Piroli and Mitra extracted it from the first derivative of a double-row transfer matrix at an imaginary half-period and fixed its square through an inversion relation \cite{Vernier}. Gehrmann and Essler extended this construction to non-diagonal boundary fields \cite{Gehrmann}, and Gehrmann identified the local cancellation mechanism behind half-period zeros in a broad class of models \cite{GehrmannGeneric}. For the isotropic XXX chain with a sufficiently strong first bond, Prosen instead constructed a spin-rotation invariant boundary matrix product operator (MPO) having nonzero overlap with the first-bond energy, and conjectured that it obeys a quadratic polynomial identity \cite{Prosen}. Here we embed Prosen's charge into Sklyanin's transfer-matrix framework and prove the projector identity analytically by differentiating the two factors of a fusion product separately at a simple zero of the boundary quantum determinant.

Varying the XXZ anisotropy together with the strength of one integrable end bond brings both mechanisms into a single Hamiltonian. On the antiferromagnetic impurity branch we construct a spin-flip even singlet-sector projector from the transported range of the dressed reflection matrix. Above a critical end-bond strength it persists across the entire range from free fermions ($\Delta=0$) through the isotropic point ($\Delta=1$) into the easy-axis regime ($\Delta>1$). On the easy-axis side the same half-chain also supports a spin-flip odd involution. Spin reversal interchanges the two spectral subspaces of the involution while preserving each subspace of the even projector, yielding a sharp structural distinction between two coexisting boundary charges at the same end.

Bethe ansatz supplies independent spectral information about these boundary sectors. For homogeneous easy-axis XXZ, Essler, Fendley and Vernier computed the eigenvalue of the odd charge on Bethe states and analysed how a boundary string flips its sign \cite[Sec.~5]{Essler}. For the XXX impurity, the exact Bethe solution \cite{FrahmZvyagin,Wang} splits into towers with and without an elementary boundary root \cite{Kattel}, which Zhakenov, Kattel and Andrei showed to occupy fractions $1/4$ and $3/4$ of the infinite-temperature spectrum \cite{ZhakenovTowers}. For the gapped XXZ impurity, Kattel and collaborators likewise separated the edge mode from the antiferromagnetic impurity bound mode \cite{KattelXXZ}. We compare these spectral pictures with our conserved operators, verify the one-magnon readout explicitly, and distinguish proved statements from many-body occupation conjectures.

\paragraph{Summary of main results.}
The principal results established in this work are:
\begin{enumerate}
 \item \emph{Transfer-matrix embedding and projector proof for the XXX impurity (Section~\ref{sec:xxx}, Appendices~\ref{app:prosencomparison} and~\ref{app:xxx}).}
 For an XXX chain with first-bond coupling more than $4/3$ times the bulk exchange, we recover Prosen's Hamiltonian boundary charge from the open-chain transfer matrix. The charge is exponentially localized and determines a conserved projector with infinite-temperature weight $3/4$ (Theorems~\ref{thm:xxxhom} and~\ref{thm:xxxprojector}). The same construction yields a conserved projector for the integrable exchange triangle (Corollary~\ref{cor:triangleprojector}) and extends to an exponentially localized conserved charge for any fixed number of boundary impurity spins.
 \item \emph{Two charges at the same end of an XXZ chain (Section~\ref{sec:xxzimp}).}
 In an XXZ chain with an integrable, sufficiently strong first bond, a conserved projector localizes near the modified end (Theorem~\ref{thm:xxzeven}). It persists from the free-fermion limit through the isotropic point into the easy-axis regime, where it coexists with a strong zero mode at the same boundary. The projector is even under spin reversal, whereas the zero mode is odd.
 \item \emph{One-magnon readout and Bethe-tower comparison (Section~\ref{sec:readout}).}
 In the easy-axis XXZ coexistence regime, the odd zero mode and the even projector detect two distinct, orthogonal one-magnon bound orbitals corresponding to the known boundary and impurity Bethe roots. For the XXX impurity, exact diagonalization up to $N=12$ strongly supports identifying the complementary weight-$1/4$ projector with the Bethe-ansatz sector in which the elementary boundary bound state is occupied (Conjecture~\ref{conj:xxxoccupation}).
\end{enumerate}

Appendix~\ref{app:halfperiod} gives the XXZ half-period normalization. Appendices~\ref{app:prosencomparison} and~\ref{app:xxx} give the Hamiltonian MPO identification and auxiliary-space estimates. Appendices~\ref{app:xxxlimit} and~\ref{sec:fieldmagnons} treat the isotropic limit of the XYZ mode and the one-magnon problem in a longitudinal field, respectively.

\subsection{The use of AI in this work}

We made extensive use of generative AI, in particular we used ChatGPT 6, 6.1 and 6.2, for both the computations and for
text generation.

The human author was interested in the broad topic of boundary modes in integrable and non-integrable spin chains. He
investigated multiple questions in this topic, and during this process he discovered the paper \cite{Prosen}. He asked
the AI whether the MPO of Prosen can be embedded into the standard boundary transfer matrix framework, and the AI solved
this problem. Afterwards the human author asked multiple follow-up questions about possible generalizations. This
eventually formed the later sections of this work.

The text of this manuscript was produced by the AI, under human supervision.
This included requests for multiple rewritings of the text. The final form of the text was written by Gemini 4 Neon, under human guidance.

\section{Two ways to extract a boundary charge}\label{sec:framework}

We seek an observable that is conserved by the Hamiltonian and retains a finite weight near the boundary as the chain grows. Sklyanin's double row supplies a commuting family from which to extract it \cite{Sklyanin}; a matrix product operator (MPO) representation lets us follow its weight along the chain. We first explain how these two representations describe the same operator (Fig.~\ref{fig:folding}(a)), state the precise norm and localization conventions, and then introduce the common fusion identity to compare two choices of spectral derivative (Fig.~\ref{fig:folding}(b)). Model-dependent calculations begin in Section~\ref{sec:xxx}, and Appendix~\ref{app:halfperiod} records the detailed normalization of the XXZ half-period derivative.

\subsection{The double row and its derivatives}\label{sec:doublerow}
We first describe the transfer matrix for a chain with local space $V$ at every site and numerical reflection matrices $K^-(u)$ and $K^+(u)$. Their entries are scalar functions of the spectral parameter, and both matrices act only on the auxiliary space. Operator-valued reflection matrices will be introduced in Section~\ref{sec:dressing}.

We number the physical spins $1,\ldots,N$ from the left, and $1,2,\ldots$ on the half-chain. The rapidity $\theta_j$ assigned to site $j$ is its inhomogeneity. We first keep these parameters arbitrary to define the commuting transfer matrices, then specify the choices that give local Hamiltonians.

An auxiliary spin $a$ of rapidity $u$ traverses the sites, reflects from the left boundary, and returns through the chain. Write $R_{ac}(u)$ for the scattering matrix of two auxiliary spins and $R_{ca}(u)=P_{ac}R_{ac}(u)P_{ac}$ for the reverse ordering, with $P_{ac}$ the exchange of the two spaces. The left reflection matrix $K^-(u)$ satisfies
\begin{equation}
 R_{ac}(u-v)K^-_a(u)R_{ca}(u+v)K^-_c(v)
 =K^-_c(v)R_{ac}(u+v)K^-_a(u)R_{ca}(u-v).
 \label{eq:reflection}
\end{equation}
The two passages through the chain are described by the monodromy matrices
\begin{equation}
\begin{aligned}
 T_a(u)&=R_{aN}(u-\theta_N)\cdots R_{a1}(u-\theta_1),\\
 \widehat T_a(u)&=R_{1a}(u+\theta_1)\cdots R_{Na}(u+\theta_N).
\end{aligned}
 \label{eq:monodromy}
\end{equation}
We join these rows at the left end with $K^-_a(u)$. Closing the other end with a numerical solution $K^+(u)$ of the dual reflection equation and tracing over the auxiliary spin gives Sklyanin's commuting transfer matrices \cite{Sklyanin},
\begin{equation}
 t_N(u)=\Tr_a\!\left[K_a^+(u)\,T_a(u)K^-_a(u)\widehat T_a(u)\right],
 \qquad [t_N(u),t_N(v)]=0.
 \label{eq:double}
\end{equation}
Throughout, a prime denotes differentiation with respect to the spectral parameter $u$, with the auxiliary representation, anisotropy, site inhomogeneities, and boundary parameters held fixed. This differentiation includes the explicit $u$-dependence of the reflection matrices $K^\pm(u)$.

The spatial range of the logarithmic derivative depends on the site rapidities $\theta_j$; for generic $\theta_j$ it can couple distant spins. For a homogeneous chain we set $\theta_1=\cdots=\theta_N=0$. With the regularity convention $R(0)=r_0P$ ($r_0\ne0$), $K^-(0)$ a nonzero scalar matrix, and $t_N(0)$ invertible, differentiating the two rows gives the same nearest-neighbour density on every bond:
\begin{equation}
 H_N(0)=\tfrac12t_N'(0)t_N(0)^{-1}-c_N\id
       =h^{\rm L}_1+\sum_{j=1}^{N-1}h_{j,j+1}+h^{\rm R}_N .
 \label{eq:homogeneousH}
\end{equation}
Here $c_N$ removes an additive scalar, $h_{j,j+1}=r_0^{-1}P_{j,j+1}R'_{j,j+1}(0)$ is the bulk density, and the numerical reflections determine the one-site end terms (the regular permutations carry the derivative of $K^-_a(u)$ to spin~1). For $R(u)=u\id+P$ and free reflections $K^-=K^+=\id$, the end terms are scalar and $H_N(0)=\sum_{j=1}^{N-1}P_{j,j+1}$.

To include a modified first bond, as in Prosen's isotropic impurity chain \cite{Prosen}, we instead set $\theta_1=\xi$, $\theta_2=\cdots=\theta_N=0$ with free reflections. For the XXX and XXZ matrices used below, unitarity makes the two undifferentiated scatterings on spin~1 scalar at $u=0$, so differentiating modifies only the end bond $(1,2)$ while leaving the bulk homogeneous wherever $t_N(0)$ remains invertible. The resulting end-bond Hamiltonians are derived explicitly for XXX in Section~\ref{sec:xxxone} and for XXZ in Section~\ref{sec:xxzH}.

For these local Hamiltonians, differentiating \eqref{eq:double} gives $[H_N,t_N'(u)]=0$ at every spectral parameter; products of transfer matrices and their partial derivatives commute with $H_N$ for the same reason. We will use this freedom to select a conserved operator localized near the boundary. To examine its spatial structure, we now rewrite the double row as an MPO.

\subsection{The double-row transfer matrix as an MPO}\label{sec:folding}

The transfer matrix in \eqref{eq:double} is written in the order of auxiliary scattering: one passage through the chain, a reflection, and the return passage. An MPO organizes the same contraction by physical site. At site $j$ we group $R_{aj}(u-\theta_j)$ with $R_{ja}(u+\theta_j)$, keeping their physical operator order. This sitewise grouping rewrites the double row as a single-row MPO without any approximation and without changing the physical Hilbert space.

To see the auxiliary space of the MPO, cut the double row between two neighbouring sites. The cut crosses both passages, leaving one auxiliary index from each. Together they form a single MPO bond index with $d_a^2$ values, where $d_a=\dim V_a$; equivalently, the double-row auxiliary space is the space of matrices on $V_a$. The numerical reflections close these combined auxiliary indices at the two ends. Choose a local operator basis $G_j^{\mu_j}$ at each physical spin, including the identity. Expanding each grouped pair in this basis gives matrices $L_j^{\mu_j}(u)$ on the double-row auxiliary space, and the transfer matrix becomes
\begin{equation}
 t_N(u)=\sum_{\mu_1,\ldots,\mu_N}
 \bra{\ell(u)}L_1^{\mu_1}(u)\cdots L_N^{\mu_N}(u)\ket{r(u)}\,
 G_1^{\mu_1}\cdots G_N^{\mu_N}.
 \label{eq:foldedmpo}
\end{equation}
Here the row and column encode $K^-$ and $K^+$, respectively; this sitewise grouping is illustrated in Fig.~\ref{fig:folding}(a). The coefficient of a given operator string is thus an ordinary product of finite matrices. For spin $1/2$ one may take the identity and the three Pauli matrices as the local basis; a single fundamental double row then has an MPO representation of bond dimension four.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  rbox/.style={draw=figblue!85!black, fill=figblue!8, rounded corners=2pt, minimum width=8.6mm, minimum height=4.8mm, inner sep=1.5pt, line width=0.65pt},
  kbox/.style={draw=figred!85!black, fill=figred!10, rounded corners=2pt, minimum height=12.4mm, inner xsep=3pt, inner ysep=1.5pt, line width=0.7pt},
  kpbox/.style={draw=figslate!85!black, fill=figslate!10, rounded corners=2pt, minimum height=12.4mm, inner xsep=3pt, inner ysep=1.5pt, line width=0.7pt},
  mpobox/.style={draw=figteal!85!black, fill=figteal!10, rounded corners=2pt, minimum width=8.8mm, minimum height=6.4mm, inner sep=1.5pt, line width=0.7pt},
  endvec/.style={rounded corners=2pt, minimum width=6.8mm, minimum height=6.4mm, inner sep=1.5pt, line width=0.7pt}
]
\node[anchor=west, font=\bfseries\small] at (-0.35, 2.38) {(a) Writing the double-row transfer matrix $t_N(u)$ as an MPO};

\node[kbox] (Km) at (0.35, 0.80) {$K^-(u)$};

\foreach \idx/\x/\lbl in {1/1.75/1, 2/3.15/2, 3/5.15/N}{
  \draw[line width=0.7pt, figslate!80!black] (\x, -0.25) -- (\x, 1.82);
  \node[font=\scriptsize, figslate!90!black] at (\x, -0.46) {site $\lbl$};
  \node[rbox] (Rt\idx) at (\x, 1.22) {$R_{a\lbl}$};
  \node[rbox] (Rb\idx) at (\x, 0.38) {$R_{\lbl a}$};
}
\node[font=\small] at (4.15, 1.22) {$\cdots$};
\node[font=\small] at (4.15, 0.38) {$\cdots$};

\node[kpbox] (Kp) at (6.55, 0.80) {$K^+(u)$};

\draw[<-, line width=0.7pt, figblue] (Km.east |- Rt1.west) -- (Rt1.west);
\draw[<-, line width=0.7pt, figblue] (Rt1.east) -- (Rt2.west);
\draw[<-, line width=0.7pt, figblue] (Rt2.east) -- (3.82, 1.22);
\draw[<-, line width=0.7pt, figblue] (4.48, 1.22) -- (Rt3.west);
\draw[<-, line width=0.7pt, figblue] (Rt3.east) -- (Kp.west |- Rt3.east);

\draw[->, line width=0.7pt, figblue] (Km.east |- Rb1.west) -- (Rb1.west);
\draw[->, line width=0.7pt, figblue] (Rb1.east) -- (Rb2.west);
\draw[->, line width=0.7pt, figblue] (Rb2.east) -- (3.82, 0.38);
\draw[->, line width=0.7pt, figblue] (4.48, 0.38) -- (Rb3.west);
\draw[->, line width=0.7pt, figblue] (Rb3.east) -- (Kp.west |- Rb3.east);

\draw[dashed, figamber, line width=0.8pt] (2.45, -0.18) -- (2.45, 1.75);
\node[font=\scriptsize, figamber, align=center] at (2.45, 1.98) {MPO bond ($\dim = d_a^2$)};

\draw[->, line width=1.05pt, figslate] (7.45, 0.80) -- (8.85, 0.80) node[midway, above=2pt, font=\scriptsize, align=center] {group by site};

\node[endvec, draw=figred!85!black, fill=figred!10] (Lvec) at (9.55, 0.80) {$\bra{\ell}$};
\node[mpobox] (L1) at (10.65, 0.80) {$L_1^{\mu_1}$};
\node[mpobox] (L2) at (11.80, 0.80) {$L_2^{\mu_2}$};
\node[font=\footnotesize] at (12.68, 0.80) {$\cdots$};
\node[endvec, draw=figslate!85!black, fill=figslate!10] (Rvec) at (13.50, 0.80) {$\ket{r}$};

\draw[line width=1.1pt, figteal!80!black] (Lvec.east) -- (L1.west);
\draw[line width=1.1pt, figteal!80!black] (L1.east) -- (L2.west);
\draw[line width=1.1pt, figteal!80!black] (L2.east) -- (12.38, 0.80);
\draw[line width=1.1pt, figteal!80!black] (12.98, 0.80) -- (Rvec.west);
\foreach \nd/\lb in {L1/\mu_1, L2/\mu_2}{
  \draw[line width=0.7pt, figslate!80!black] (\nd.north) -- ++(0, 0.40) node[above=1pt, font=\scriptsize] {$G^{\lb}$};
  \draw[line width=0.7pt, figslate!80!black] (\nd.south) -- ++(0, -0.40);
}

\draw[figslate!35, line width=0.5pt] (-0.35, -0.82) -- (14.15, -0.82);

\node[anchor=west, font=\bfseries\small] (btitle) at (-0.35, -1.20) {(b) Two spectral mechanisms from the common fusion identity \eqref{eq:fusionframework}};

\node[
  anchor=north west,
  draw=figblue!55, fill=figblue!4, rounded corners=4pt, line width=0.65pt,
  inner xsep=8pt, inner ysep=7pt, text width=13.9cm, align=left, font=\footnotesize
] (box1) at (-0.35, -1.52) {
  {\bfseries\color{figblue!90!black}1.\ Fundamental zero (easy-axis XXZ, $u_*=\ii\pi/2$):}\;
  Both factors vanish, $T_N(u_*)=0$, while $\kappa(s)=4\cosh^4\eta\,s^2+O(s^4)$. Expanding $T_N(u_*+s)T_N(u_*-s)=\kappa(s)\id+\widetilde t_N^{[1]}(s)$ at $O(s^2)$ yields\\[5pt]
  \centering\color{figblue!90!black}$-T_N'(u_*)^2 \to 4\cosh^4\eta\,\id \;\Rightarrow\; \Psi_{\rm o}=\lim_{N\to\infty}\frac{\ii T_N'(u_*)}{2\cosh^2\eta},\quad \Psi_{\rm o}^2=\id\;\;\text{(odd involution)}.$
};

\node[
  anchor=north west,
  draw=figred!55, fill=figred!4, rounded corners=4pt, line width=0.65pt,
  inner xsep=8pt, inner ysep=7pt, text width=13.9cm, align=left, font=\footnotesize,
  below=6pt of box1
] (box2) {
  {\bfseries\color{figred!90!black}2.\ Simple scalar zero (XXX impurity, $z=b-1$):}\;
  $\delta_N(z)=0$, $\delta_N'(z)\ne 0$, and $t_N(z)t_N(z-1)\to 0$ after normalization. Forming $X_N=t_N'(z)t_N(z-1)/\delta_N'(z)$ and $Y_N=t_N(z)t_N'(z-1)/\delta_N'(z)$ gives\\[5pt]
  \centering\color{figred!90!black}$X+Y=\id,\;\; XY=\lim_{N\to\infty}\frac{t_N(z)t_N(z-1)\,t_N'(z)t_N'(z-1)}{\delta_N'(z)^2}=0 \;\Rightarrow\; X(\id-X)=0 \;\Rightarrow\; X^2=X,\; Y^2=Y.$
};
\end{tikzpicture}
\caption{(a)~Grouping the outgoing and return $R$-matrices at each physical site rewrites Sklyanin's double-row transfer matrix \eqref{eq:double} as an MPO of auxiliary bond dimension $d_a^2$ acting on the same physical chain, with $K^\mp(u)$ encoded in the boundary vectors $\bra{\ell},\ket{r}$. (b)~Comparison of the two spectral mechanisms extracted from the first fusion identity \eqref{eq:fusionframework}, developed in Sections~\ref{sec:commonfusion}--\ref{sec:prosenframework}.}\label{fig:folding}
\end{figure}

The same rewriting applies to the operators extracted from the transfer family. Differentiation replaces one local tensor or one boundary vector by its derivative and sums over all possible insertion positions. This sum can itself be written as an MPO by adding an auxiliary index that records whether the derivative has been inserted. Multiplying two double rows first combines their double-row auxiliary spaces and multiplies their physical operators at each site. Invariant subspaces can then reduce the resulting auxiliary dimension. Appendix~\ref{app:xxxfolding} will carry out these steps explicitly for the XXX charge and recover its 16-dimensional MPO.

The two representations serve complementary purposes: the transfer family guarantees conservation, whereas the MPO exposes operator-string coefficients and makes spatial decay accessible to a finite-dimensional calculation (decay itself depends on the local tensors and boundary vectors at the chosen rapidity). For the XXX Hamiltonian, Appendices~\ref{app:prosencomparison} and~\ref{app:xxx} compare the folded transfer-derivative tensors directly with the continuous-time limit of Prosen's MPO \cite{Prosen}.

\subsection{What boundary localization means}\label{sec:definition}

Conservation does not by itself distinguish a boundary charge from an extensive bulk charge. To quantify how much of an operator remains beyond the first $r$ spins, we use $\Tr$ for the ordinary trace and $\tr_D=\Tr_D/\dim D$ for the normalized trace over a space $D$. Tensoring finite-support operators with identities defines the infinite-temperature product trace $\omega$ on the half-chain, with finite-chain restriction $\omega_N=\tr_{\mathcal H_N}$ on $\mathcal H_N=V^{\otimes N}$. The corresponding Hilbert--Schmidt inner product and norm are $\ip{A}{C}=\omega(A^\dagger C)$ and $\|A\|_2^2=\ip{A}{A}$.

Let $\mathbb E_r$ denote the conditional expectation onto the first $r$ spins, obtained by taking the normalized trace over sites $j>r$, so that $\mathbb E_0 Q=\omega(Q)\id$. By a \emph{conserved boundary mode} we mean a Hermitian operator $Q$ in the tracial Hilbert space satisfying
\begin{equation}
 \omega(Q)=0,\qquad 0<\|Q\|_2<\infty,\qquad
 \alpha_t(Q)=Q,\qquad
 0<\|Q-\mathbb E_r Q\|_2\le C\,e^{-r/\ell_{\rm loc}},
 \label{eq:modedef}
\end{equation}
where $\alpha_t$ is the half-chain Hamiltonian evolution. The strict lower bound requires the tail to remain positive for every finite $r$, excluding strictly finite-support charges that decouple from the bulk. Finite-volume conservation reads $[H_N,Q_N]=0$; we state separately when a sequence is exactly conserved at finite $N$ and when the limit holds in operator norm rather than tracial $L^2$. Writing the $j$-th shell as $q_j=(\mathbb E_j-\mathbb E_{j-1})Q$ for $j\ge 1$, orthogonality of the conditional expectations gives
\begin{equation}
 \|Q-\mathbb E_r Q\|_2^2=\sum_{j>r}\|q_j\|_2^2.
 \label{eq:shelldef}
\end{equation}
In an orthonormal local operator basis $G_j^{\mu_j}$ with $G_j^0=\id$, the squared tail is simply the sum of squared coefficients of all operator strings reaching beyond site $r$. For an MPO of bond dimension $\chi$ whose site-1 tensor is absorbed into the left boundary row $\bra{a^{\mu_1}}$, each finite restriction takes the form
\begin{equation}
 \mathbb E_r Q=\sum_{\mu_1,\ldots,\mu_r}
 \bra{a^{\mu_1}}M_2^{\mu_2}\cdots M_r^{\mu_r}\ket{r_*}\,
 G_1^{\mu_1}\cdots G_r^{\mu_r},\qquad r\ge1,
 \label{eq:boundarympodef}
\end{equation}
allowing the shell weights \eqref{eq:shelldef} to be estimated directly from finite-dimensional matrices.

Whereas a quasilocal \emph{bulk} charge has squared norm growing linearly with system size \cite{Ilievski}, finite $\|Q\|_2$ in \eqref{eq:modedef} protects at least $|\ip{O}{Q}|^2/\|Q\|_2^2$ of the time-averaged autocorrelation of a centered local boundary observable $O$ via Mazur's bound \cite{Mazur}. Localization does not by itself fix the spectrum of $Q$: a strong zero mode obeys $\Psi^2=\id$ and anticommutes with a symmetry $\mathcal P$, forcing equal sector weights $1/2$ \cite{Fendley}, whereas conservation alone allows unequal weights. In the spin-$1/2$ models below, the spectrum follows from the common fusion identity introduced next.

\subsection{The common fusion identity}\label{sec:commonfusion}

To determine the spectra of the boundary charges, we use the first fusion identity for an open spin-$1/2$ chain. It combines two fundamental auxiliary lines at a fixed rapidity separation into spin-zero and spin-one channels \cite{Fusion,YangFusion}. The spin-zero channel is one-dimensional and contributes a scalar times the identity on the physical chain. The spin-one channel gives a transfer matrix with a three-dimensional auxiliary space. Both examples below use this same decomposition.

Write $\eta_{\rm f}$ for the fusion shift: $\eta_{\rm f}=\eta$ for XXZ (with anisotropy $\Delta=\cosh\eta$) and $\eta_{\rm f}=1$ for the rational matrix $R(u)=u\id+P$. Absorbing scalar fusion prefactors into the spin-one transfer matrix $t_N^{[1]}$, we write the exact finite-chain identity as
\begin{equation}
 t_N(u)t_N(u-\eta_{\rm f})
 =\delta_N(u)\id+t_N^{[1]}(u-\eta_{\rm f}/2).
 \label{eq:fusionframework}
\end{equation}
Here $\delta_N$ is the scalar quantum-determinant contribution. It depends on the bulk weights, the site rapidities and the numerical reflections. The fused transfer matrix on the right is an operator on the same physical chain as the two fundamental factors on the left.

The same identity can look like an inversion relation. For the boundary choices below, the transfer matrix with unnormalized $R$ weights obeys crossing, $t_N(-u-\eta_{\rm f})=t_N(u)$, so the left side of \eqref{eq:fusionframework} can equally be written $t_N(u)t_N(-u)$. Scalar normalization changes the prefactors of both terms on the right. In the regimes used below, the normalized spin-one contribution and the required derivatives decay as the far boundary recedes, leaving an asymptotic inversion relation; the decay of this discarded spin-one remainder requires a separate estimate.

\subsection{Example: a fundamental zero in easy-axis XXZ}\label{sec:knownmodes}

Vernier, Yeh, Piroli and Mitra use a free end and a tuned diagonal field at the distant end of the easy-axis XXZ chain \cite{Vernier}. Denote their scalar-normalized transfer matrix on $N$ spins by $T_N(u)$. It vanishes at the imaginary half-period $u_*=\ii\pi/2$. This follows from a local cancellation: each pair of scattering matrices carries a particular auxiliary matrix through the bulk, and its trace with the closing reflection vanishes. Differentiation breaks the cancellation at one position. The resulting $T_N'(u_*)$ is conserved, and its operator strings localize at the free end. Appendix~\ref{app:halfperiod} gives the boundary matrices and normalizations; more general cancellation criteria were obtained by Gehrmann \cite{GehrmannGeneric}.

\paragraph{Spin-flip parity and boundary conditions.}
With two spin-flip invariant ends, the transfer matrix would satisfy
\[
 F_Nt_N(u)F_N=t_N(u),\qquad F_N=\prod_{j=1}^N\sigma_j^x.
\]
Every spectral derivative would then also be even, including at a zero of $t_N(u)$. Such derivatives cannot converge to a nonzero odd charge. The construction used here instead has a tuned longitudinal field at the distant end. At finite $N$, spin reversal exchanges the two signs of this field and hence two different transfer families. The derivative is exactly conserved for the corresponding Hamiltonian with that boundary field; it becomes odd in the half-chain limit. In this limit, the field-sign-dependent correction vanishes in normalized Hilbert--Schmidt norm, while the contribution localized at the free end survives \cite{Vernier}. Removing the distant field changes the commutator only by a term that vanishes with the spatial tail.

To determine the square of this derivative, specialize the common fusion identity \eqref{eq:fusionframework} to $\eta_{\rm f}=\eta$. Crossing replaces the shifted second argument by $-u$, and the $\ii\pi$ periodicity turns $-u$ into $u_*-s$ when $u=u_*+s$. In the normalization of $T_N$, the exact identity becomes
\begin{equation}
 T_N(u_*+s)T_N(u_*-s)
 =\kappa(s)\id+\widetilde t_N^{[1]}(s).
 \label{eq:halfcompare}
\end{equation}
The term $\widetilde t_N^{[1]}(s)$ is the spin-one transfer matrix in \eqref{eq:fusionframework}, with its argument shifted and its scalar normalization adjusted. It is the finite-size remainder in the inversion relation. Appendix~\ref{app:halfperiod} gives the exact conversion, including $\kappa(s)=4\cosh^4\eta\,s^2+O(s^4)$.

Both fundamental factors vanish at $s=0$, so the coefficient of $s^2$ on the left is $-T_N'(u_*)^2$. The estimate of Ref.~\cite[Supplemental Material, App.~C]{Vernier} shows that the corresponding Taylor coefficient of $\widetilde t_N^{[1]}$ vanishes in normalized Hilbert--Schmidt norm as $N\to\infty$. Matching the scalar coefficient and fixing the normalization therefore gives a Hermitian half-chain charge
\begin{equation}
 \Psi_{\rm o}=\lim_{N\to\infty}\frac{\ii T_N'(u_*)}{2\cosh^2\eta},
 \qquad \Psi_{\rm o}^2=\id.
 \label{eq:oddmechanism}
\end{equation}
This identity fixes the eigenvalues to $\pm1$; spin reversal flips the sign of $\Psi_{\rm o}$ and exchanges the projectors $(\id\pm\Psi_{\rm o})/2$, so the two outcomes have equal infinite-temperature weight \cite{Fendley,Vernier}. Non-diagonal boundary extensions \cite{Gehrmann} are summarized in Appendix~\ref{app:halfperiod}, and Section~\ref{sec:xxzodd} applies the same mechanism with a modified first bond.

\subsection{Example: a scalar fusion zero in the XXX impurity}\label{sec:prosenframework}

Prosen's isotropic impurity charge has nonzero overlap with the first-bond energy and is even under spin reversal \cite{Prosen}. We obtain it from the same fusion identity \eqref{eq:fusionframework}, now with $\eta_{\rm f}=1$, $R(u)=u\id+P$ and $\theta_1=b$ as the only nonzero site rapidity. Section~\ref{sec:xxx} constructs the charge for the XXX Hamiltonian and identifies it with Prosen's continuous-time MPO.

On the localized branch $1/2<b<1$, the scalar $\delta_N(u)$ has a simple zero at $z=b-1$. At this point $t_N(z)t_N(z-1)$ equals the spin-one term in \eqref{eq:fusionframework}, rather than a product of two vanishing factors. Section~\ref{sec:xxxprojector} will prove that the normalized fused term and its derivative decay exponentially, so the first derivative of \eqref{eq:fusionframework} has a scalar limit. To resolve the two boundary sectors instead of summing them to the identity, we form the two partial derivatives
\begin{equation}
 X_N=\frac{t_N'(z)t_N(z-1)}{\delta_N'(z)},\qquad
 Y_N=\frac{t_N(z)t_N'(z-1)}{\delta_N'(z)} .
 \label{eq:derivativepair}
\end{equation}
Their sum differentiates the fusion product and tends to $\id$, while commutativity allows us to prove that their limits are complementary orthogonal projectors by a general algebraic mechanism.

The mechanism is already visible on two commuting $2\times 2$ diagonal matrices $A(x)=\operatorname{diag}(x,1)$ and $B(y)=\operatorname{diag}(1,y)$: their product $G(x,y)=A(x)B(y)$ vanishes at $x=y=0$, while $\partial_x G(0,0)=\operatorname{diag}(1,0)$ and $\partial_y G(0,0)=\operatorname{diag}(0,1)$ are complementary coordinate projectors. More generally, let $\mathcal G_N(x,y)=c_N A_N(x)B_N(y)$ be formed from two differentiable operators in a commuting family, evaluated at $x=y=0$ (for \eqref{eq:derivativepair}, $\mathcal G_N(x,y)=t_N(z+x)t_N(z-1+y)/\delta_N'(z)$), with scalar normalization $c_N$ chosen so that the directional derivative along $x=y$ tends to the identity. If
\begin{align}
 \partial_x \mathcal G_N&\longrightarrow X,\qquad
 (\partial_x+\partial_y)\mathcal G_N\longrightarrow\id
       &&\text{in }L^2,\nonumber\\
 \|\mathcal G_N\|_2\,\|\partial_x\partial_y \mathcal G_N\|_2&\longrightarrow0,
       &&X=X^\dagger,
 \label{eq:partialscriterion}
\end{align}
then $\partial_y \mathcal G_N\to\id-X$ and $X$ is an orthogonal projector. Indeed, commutativity gives the exact factorization
\begin{equation}
 (\partial_x \mathcal G_N)(\partial_y \mathcal G_N)=\mathcal G_N\,\partial_x\partial_y \mathcal G_N.
 \label{eq:partialsfact}
\end{equation}
By the tracial H\"older inequality $\|AB\|_1\le\|A\|_2\|B\|_2$, the right-hand side tends to zero in $L^1$ while the left-hand side converges to $X(\id-X)$ in $L^1$, proving $X^2=X$. (The opposite directional derivative along $x=-y$ directly yields the involution $2X-\id$.) Section~\ref{sec:xxxprojector} verifies \eqref{eq:partialscriterion} for the XXX impurity and establishes the normalized traces $3/4$ and $1/4$ of the two projectors and their spatial decay. Interpreting either sector as an occupation requires the independent calculation on states undertaken in Section~\ref{sec:readout}.

\subsection{Comparison of the two mechanisms}\label{sec:differencetest}

Both constructions extract conserved boundary operators from \eqref{eq:fusionframework} by controlling its spin-one remainder, as contrasted in Fig.~\ref{fig:folding}(b): a double zero with two vanishing fundamental factors fixes the \emph{square} of a single derivative, whereas a simple scalar zero splits the first derivative into complementary orthogonal projectors via \eqref{eq:partialsfact}. Table~\ref{tab:mechanisms} summarizes the transfer constructions and half-chain charges developed in the remainder of the paper.

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Transfer operation and half-chain charge. The sector fractions are the normalized traces of the projectors. The singlet projector and the odd mode of the XXZ impurity coexist in the region specified in Section~\ref{sec:xxzphases}.}\label{tab:mechanisms}
\begin{tabular}{@{}p{.26\linewidth}p{.35\linewidth}p{.33\linewidth}@{}}
\toprule
Boundary & Operation & Half-chain result\\
\midrule
Easy-axis XXZ, free end & First derivative at the half-period & \raggedright Odd involution; fractions $1/2,1/2$\tabularnewline
XXX bond or triangle & Partial derivatives of a fused product & \raggedright Two projectors; fractions $1/4,3/4$\tabularnewline
Further XXX spins & Same partial derivative & \raggedright Localized charge with nonzero boundary overlap\tabularnewline
XXZ impurity & Transported range of the dressed reflection matrix (Section~\ref{sec:xxzeven}) & \raggedright Even projector; fraction $1/4$ above threshold\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\section{Boundary projectors in XXX chains with impurity spins}\label{sec:xxx}
We first ask which element of the commuting family gives the charge of a single modified bond. Consider spin-$1/2$ sites $1,\ldots,N$ with a free right end, and write $g$ for the ratio of first-bond to bulk exchange. In Prosen's sign convention, and up to an additive constant, the Hamiltonian is
\begin{equation}
 H_N^{\rm P}(g)=-gP_{12}-\sum_{j=2}^{N-1}P_{j,j+1},\qquad
 P_{jk}=\tfrac12\big(\id+\boldsymbol{\sigma}_j\cdot\boldsymbol{\sigma}_k\big).
 \label{eq:prosenH}
\end{equation}
The bulk is isotropic on every bond. For $g>4/3$ Prosen found a spin-rotation invariant conserved operator localized near site~1 \cite{Prosen}. This threshold also occurs in the impurity spectrum \cite{Kattel}. The logarithmic derivative at zero gives this Hamiltonian. To isolate the boundary charge, we differentiate one factor of a product of two transfer matrices at a zero of the fusion scalar. We prove exponential decay by following the auxiliary tensors along the chain and obtain the projector identity from the complementary derivative. The resulting Hamiltonian charge has the same Pauli coefficients as Prosen's continuous-time MPO after an overall rescaling.

\subsection{Choosing the reflection matrix}\label{sec:dressing}
To isolate the dependence on the first-site rapidity, we combine the two scattering matrices at site~1 with the numerical left reflection,
\begin{equation}
 K_{a1}(u)=R_{a1}(u-\theta_1)\,K^-_a(u)\,R_{1a}(u+\theta_1).
 \label{eq:foldfirstsite}
\end{equation}
The factors of the monodromy matrices on sites $2,\ldots,N$ then enclose $K_{a1}(u)$ in the auxiliary trace. This groups the dependence on $\theta_1$ into a matrix acting on $V_a\otimes V_1$, while retaining the full transfer matrix \eqref{eq:double}. Section~\ref{sec:xxxone} evaluates this matrix explicitly, and Section~\ref{sec:xxxresidue} uses its fusion zero to construct the boundary charge.

More generally, let $B$ be the physical space represented in the boundary matrix, with $B=V_1$ for \eqref{eq:foldfirstsite}. The entries of $K_{aB}(u)=\sum_{ij}E_{ij}^{(a)}\otimes K_{ij}(u)$ are operators on $B$. The operator-valued reflection equation acts on $V_a\otimes V_c\otimes B$ and reads
\begin{equation}
 R_{ac}(u-v)K_{aB}(u)R_{ca}(u+v)K_{cB}(v)
 =K_{cB}(v)R_{ac}(u+v)K_{aB}(u)R_{ca}(u-v).
 \label{eq:operatorreflection}
\end{equation}
We obtain such a matrix by dressing the numerical reflection with the scattering on a physical spin. Let $L_{aB}(u)$ describe this scattering. The defining exchange relation (RTT) and the dressed reflection matrix are
\begin{align}
 R_{ac}(u-v)L_{aB}(u)L_{cB}(v)
   &=L_{cB}(v)L_{aB}(u)R_{ac}(u-v),\nonumber\\
 K^{\rm dr}_{aB}(u)
   &=L_{aB}(u-\xi)\,(K^-_a(u)\otimes\id_B)\,L_{aB}(-u-\xi)^{-1}. \label{eq:olddress}
\end{align}
The shift $\xi$ is the inhomogeneity of that physical site. To check the second line, put $L_\xi(w)=L(w-\xi)$. RTT at $(-u,v)$ and bulk unitarity allow the inverse on the return leg to pass the outgoing leg,
\[
 L_{\xi,a}(-u)^{-1}R_{ca}(u+v)L_{\xi,c}(v)
 = L_{\xi,c}(v)R_{ca}(u+v)L_{\xi,a}(-u)^{-1}.
\]
Substitute \eqref{eq:olddress} into \eqref{eq:operatorreflection}. Apply this interchange identity, use the numerical reflection equation \eqref{eq:reflection} for $K^-$, and interchange the two outgoing and the two return legs by RTT. These operations establish the operator-valued reflection equation for $K^{\rm dr}$, with any common scalar normalization of $K$. Repeating the calculation absorbs consecutive spins into the boundary matrix \cite{Sklyanin,MR}. For the fundamental rational matrix $R(u)=u\id+P$, unitarity gives $R(-u-\xi)^{-1}\propto R(u+\xi)$, which recovers \eqref{eq:foldfirstsite} at $\xi=\theta_1$.

\subsection{A boundary impurity in the homogeneous XXX chain}\label{sec:xxxone}
Take $R_{aj}(u)=u\id+P_{aj}$, $K^-=K^+=\id$, and $\theta_1=b$ in \eqref{eq:double}. Combining the two factors at site~1 as in \eqref{eq:foldfirstsite} gives
\begin{equation}
 K_{a1}(u)=R_{a1}(u-b)R_{a1}(u+b)=(u^2+1-b^2)\id+2uP_{a1}.
 \label{eq:xxxk}
\end{equation}
For the Hamiltonian set $\theta_2=\cdots=\theta_N=0$. Since $K(0)=(1-b^2)\id$ and $K'(0)=2P_{a1}$, the permutations $R(0)=P$ take the derivative of the boundary matrix to the first bond. Differentiating either bulk row gives one copy of the nearest-neighbour exchange. Denoting this homogeneous-bulk double row by $t_N^{\rm hom}(u)$, the free right trace gives
\begin{equation}
 \tfrac12\big(t_N^{\rm hom}\big)'(0)\,t_N^{\rm hom}(0)^{-1}
       -\tfrac12\id=-H_N^{\rm P}(g),\qquad g=(1-b^2)^{-1}.
 \label{eq:prosenlogH}
\end{equation}
The one boundary inhomogeneity specifies the Hamiltonian for every finite $N$. Extracting its edge charge requires a second choice of rapidity.

\subsection{The boundary fusion residue}\label{sec:xxxresidue}
Fusing two auxiliary spin-$1/2$ lines gives a triplet transfer matrix and a scalar singlet term \cite{Fusion}. In our normalization
\begin{align}
 t_N(u)t_N(u-1)&=t_N^{[1]}(u-\tfrac12)+\delta_N(u)\id,\nonumber\\
 \delta_N(u)&=\mathcal C(u;b)F(u)^{N-1},\qquad
 \mathcal C(u;b)=\frac{4(1-u^2)}{1-4u^2}D_b(u),\nonumber\\
 D_\xi(u)&=\big((u+1)^2-\xi^2\big)\big((u-1)^2-\xi^2\big),\qquad
 F(u)=(1-u^2)^2.           \label{eq:det}
\end{align}
The $N-1$ sites $j\ge2$ each contribute $F$, the shifted site~1 contributes $D_b$, and the prefactor is the free-end singlet contraction. This follows by inserting the antisymmetrizer in the two auxiliary spaces and using $R(u)R(-u)=(1-u^2)\id$ on the return path. For $g>4/3$ take $b=\sqrt{1-1/g}\in(1/2,1)$. The boundary factor vanishes at $z=b-1$, inside $|u|<1/2$. Write $t_N=t_N^{\rm hom}$ for the double row with homogeneous bulk and put $F=F(z)$. The derivative of the singlet scalar fixes the normalization of the residue,
\begin{equation}
 C_b=\frac{32b^2(b-2)(1-b)}{(2b-1)(2b-3)},\qquad
 X_N=\frac{t_N'(z)t_N(z-1)}{C_b F^{N-1}}.                       \label{eq:residue}
\end{equation}
Since $C_b F^{N-1}=\delta_N'(z)$, this is a normalized \emph{partial} derivative: we hold the second transfer argument fixed when differentiating. The two complementary residues are related by crossing, as shown in Appendix~\ref{app:metric}. Crossing gives $t_N(z-1)=t_N(-z)$. Writing $P^\pm=(\id\pm P)/2$ for the symmetric and antisymmetric two-spin projectors and setting $a=1-b$, the boundary matrices at $-a$ and $a$ are $4aP^-$ and $4aP^+$, respectively. The real-rapidity palindrome in \eqref{eq:double} makes both transfer matrices positive at these points. Hermiticity of $t_N(u)$ on the real axis also gives Hermiticity of its derivative, and commutativity makes $X_N$ Hermitian for every $N$.

Away from the zero, when the normalized product approaches a \emph{nonzero} scalar, the shifted transfer matrix acts as a quasi-inverse after division by that scalar. At the simple zero this division is singular. Formally, for invertible $t_N(u)$ the numerator can be written $[t_N'(u)t_N(u)^{-1}]\,[t_N(u)t_N(u-1)]$. Only their normalized product has the required regular limit. Equation~\eqref{eq:derivativepair} gives the finite residue that one would lose by substituting an ordinary logarithmic derivative at $z$.

\begin{theorem}[Transfer-matrix realization of Prosen's Hamiltonian MPO]\label{thm:xxxhom}
For $g>4/3$ the residues $X_N$ of \eqref{eq:residue} converge in tracial $L^2$ to $X_H$. The charge
\begin{equation}
 Q_H=X_H-\tfrac34\id
    =\lim_{N\to\infty}\left[
       \frac{(t_N^{\rm hom})'(z)t_N^{\rm hom}(z-1)}
            {C_b(1-z^2)^{2(N-1)}}-\tfrac34\id\right]              \label{eq:xxxstatic}
\end{equation}
is centered and conserved. Its localization bound and its overlap with the first bond are
\begin{align}
 \|X_H-X_N\|_2^2&\le CN^2\rho^{N-1},\qquad
 \rho=\frac{z^2(z^2+2)}{(1-z^2)^2}<1,                         \label{eq:matchhom}\\
 \ip{\sigma_1^x\sigma_2^x}{Q_H}
 &=\frac{(2b-1)(1+b-b^2)}{4b(1-z^2)^2}>0.                   \label{eq:probehom}
\end{align}
Let $Q_{\rm P}^{H}(g)$ be Prosen's continuous-time MPO, obtained by taking the Pauli-coefficient limits of $\tau Q_{\rm P}(\tau,g\tau)$ as $\tau\downarrow0$, where $Q_{\rm P}(\tau,\omega)$ is Prosen's discrete-time MPO with bulk and boundary step parameters $\tau$ and $\omega=g\tau$ (Appendix~\ref{app:prosencomparison}). Then
\begin{equation}
 \sqrt{3}\, Q_{\rm P}^{H}(g)=\alpha_H Q_H,\qquad
 \alpha_H=-\frac{48z^4(1+z^2)^2}{(1-4z^2)(2-b)(3-b)} .
 \label{eq:prosenhamnorm}
\end{equation}
The equality holds for all Pauli coefficients and hence in the half-chain tracial space.
\end{theorem}
\begin{proof}
\emph{Step 1: Exponential decay and boundary overlap.}
Writing the product of the two transfer matrices as an MPO contracts the row at site~1 and one bulk tensor for each of the remaining spins. The two positive metrics \eqref{eq:metrics} in Appendix~\ref{app:metric} bound the squared norm of a contraction over $N-1$ bulk sites by a constant times $\rho^{N-1}$ on the decaying blocks. Differentiation inserts one tensor in at most $N$ positions and gives \eqref{eq:matchhom}. The strict contraction follows from $(1-z^2)^2-z^2(z^2+2)=1-4z^2>0$. Contracting the identity and the first-bond Pauli words using the rows and closing column of Appendix~\ref{app:xxxfolding} gives $\omega(X_H)=3/4$ and \eqref{eq:probehom}.

\emph{Step 2: Conservation and unbounded support.}
Each $X_N$ commutes with $H_N^{\rm P}(g)$ by \eqref{eq:prosenlogH}. In the half-chain generator the only extra term is the commutator with the last bond. Since $X_{N-1}$ acts trivially on sites $N,N+1$, the commutator has $L^2$ norm at most $2\|X_N-X_{N-1}\|_2$, which tends to zero by \eqref{eq:matchhom}. Closedness of the generator gives conservation. To see that the tail reaches arbitrarily far, suppose that $Q_H$ ended at site $r$. The coefficient of $\sigma_{r+1}^a$ in its commutator with the Hamiltonian would force $[Q_H,\sigma_r^a]=0$ for each $a=x,y,z$. Repeating this argument through the first bond, whose coupling is nonzero, leaves only a scalar, contradicting \eqref{eq:probehom}.

\emph{Step 3: Identification with Prosen's Hamiltonian MPO.}
The Hamiltonian limit of Prosen's tensors is given in Appendix~\ref{app:prosencomparison}. The one-site identities \eqref{eq:hamgaugerel} intertwine these limiting tensors with the quotient tensors of the homogeneous transfer residue. Applying the identities to each site gives \eqref{eq:prosenhamnorm} on every Pauli word.
\end{proof}

Structurally, the derivative product cannot be replaced by a single point value of an irreducible fused transfer matrix. As proved in Appendix~\ref{app:metric} by computing the rank across the cut $(1,2)\,|\,(3,4)$, the centered charge $Q_H$ has minimal MPO bond dimension~$16$, whereas a single irreducible auxiliary spin-$j$ transfer matrix transmits at most one copy each of spins $0,1,2$ across a two-site cut and hence has rank at most~$9$ (or~$10$ after subtracting a scalar).

\subsection{The XXX projector and its boundary sectors}\label{sec:xxxprojector}
The partial derivative at the fusion zero gives more than the decay estimate of Theorem~\ref{thm:xxxhom}. Differentiating the other factor yields a complementary operator, and their product fixes the spectrum of the charge via the criterion \eqref{eq:partialscriterion}. Section~\ref{sec:bethetowers} compares its eigenspaces with the Bethe towers. Prosen proposed, without an analytic proof, that his boundary charge obeys
\begin{equation}
 Q_{\rm P}^2-2cQ_{\rm P}=3c^2\id,\qquad
 c=\sqrt{\ip{Q_{\rm P}}{Q_{\rm P}}/3}>0
 \label{eq:prosenquadratic}
\end{equation}
\cite[Eq.~(22)]{Prosen}. If this relation holds, factoring the polynomial gives the two possible eigenvalues $3c$ and $-c$, or equivalently the projector $(Q_{\rm P}+c\id)/(4c)$. We prove this quadratic identity for the continuous-time MPO identified in Theorem~\ref{thm:xxxhom}.

\begin{theorem}[Projector property of the XXX residue]\label{thm:xxxprojector}
For the homogeneous-bulk Hamiltonian \eqref{eq:prosenH} at $g>4/3$, let $Q_H$ be the charge \eqref{eq:xxxstatic} and set $X_H=Q_H+3\id/4$. Then $X_H$ is a conserved orthogonal projector in the half-chain tracial algebra:
\begin{equation}
 X_H^2=X_H,\qquad \omega(X_H)=\tfrac34,\qquad
 Q_H^2+\tfrac12Q_H-\tfrac3{16}\id=0.
 \label{eq:xxxprojector}
\end{equation}
Its centered part has the spatial decay of Theorem~\ref{thm:xxxhom}.
Equivalently, Prosen's Hamiltonian MPO satisfies
\begin{equation}
 (Q_{\rm P}^{H})^2-2c_H Q_{\rm P}^{H}=3c_H^2\id,\qquad
 c_H=-\frac{\alpha_H}{4\sqrt3}=\sqrt{\ip{Q_{\rm P}^{H}}{Q_{\rm P}^{H}}/3}>0 .
 \label{eq:prosenhamquadratic}
\end{equation}
\end{theorem}
\begin{proof}
Use $t_N=t_N^{\rm hom}$, $b=\sqrt{1-1/g}$, $z=b-1$ and $F=(1-z^2)^2$, and write $X$ for the limit $X_H$ during the proof. In addition to $X_N$ in \eqref{eq:residue}, define
\begin{align}
 Y_N&=\frac{t_N(z)t_N'(z-1)}{C_bF^{N-1}},&
 G_N&=\frac{t_N(z)t_N(z-1)}{F^{N-1}},&
 S_N&=\frac{t_N'(z)t_N'(z-1)}{F^{N-1}},
 \label{eq:xxxprojectorproducts}
\end{align}
so that $G_N=C_b\mathcal G_N(0,0)$ and $S_N=C_b\partial_x\partial_y\mathcal G_N(0,0)$ in the notation of \eqref{eq:partialscriterion}.
\emph{Step 1: Decay of $G_N$ and polynomial bound on $S_N$.}
Appendix~\ref{app:xxxproduct} proves the bounds
\begin{equation}
 \|G_N\|_2\le C\rho^{(N-1)/2},\qquad
 \|S_N\|_2\le CN^2,\qquad 0<\rho<1.
 \label{eq:xxxproductbounds}
\end{equation}
The first uses the cancellation of the undifferentiated boundary row; the second uses the contractive bulk blocks and counts the two derivative insertions. All constants are finite at fixed couplings.

\emph{Step 2: Sum of partial derivatives.}
The once-differentiated inversion identity \eqref{eq:inversion}, with its derivative error controlled in Appendix~\ref{app:xxxproduct}, gives
\begin{equation}
 C_b(X_N+Y_N)-(N-1)\frac{F'(z)}{F}G_N\ \longrightarrow\ C_b\id
 \quad\text{in }L^2.
 \label{eq:xxxsumlimit}
\end{equation}
The term containing $G_N$ vanishes by \eqref{eq:xxxproductbounds}. Since $X_N\to X$ in $L^2$, we obtain $Y_N\to\id-X$ in $L^2$.

\emph{Step 3: Orthogonality and boundedness.}
Commutativity of the transfer family also holds for its derivatives. Reordering the four factors therefore gives the exact finite-chain factorization \eqref{eq:partialsfact},
\begin{equation}
 X_NY_N=C_b^{-2}G_NS_N,\qquad
 \|X_NY_N\|_1\le CN^2\rho^{(N-1)/2}\longrightarrow0,
 \label{eq:xxxorthogonality}
\end{equation}
where $\|A\|_1=\omega(|A|)$ and the inequality is the tracial H\"older bound. Multiplication maps $L^2\times L^2$ continuously to $L^1$. Hence $X_NY_N\to X(\id-X)$ in $L^1$, proving $X^2=X$. Since $X$ is a self-adjoint idempotent in $L^2$ of the tracial von Neumann algebra, its spectral measure is supported on $\{0,1\}$ and $X$ is automatically a bounded orthogonal projector ($\|X\|_\infty\le1$). Its trace and conservation follow from Theorem~\ref{thm:xxxhom}; recalling $X=X_H=Q_H+3\id/4$ yields the quadratic relation in \eqref{eq:xxxprojector}.
By \eqref{eq:prosenhamnorm}, $Q_{\rm P}^{H}=c_H(3\id-4X_H)$. Squaring and using $X_H^2=X_H$ and $\omega(X_H)=3/4$ gives \eqref{eq:prosenhamquadratic}.
\end{proof}
The proof uses transfer matrices with homogeneous bulk throughout. The condition $g>4/3$ enters through $\rho<1$; at the threshold the contraction argument fails. The projector identity holds in the half-chain limit.

More generally, if a bounded Hermitian charge obeys the quadratic identity $(Q-q_0\id)(Q-q_1\id)=0$ with $q_0\ne q_1$, its spectrum lies in $\{q_0,q_1\}$ and the identity gives the conserved orthogonal projector $\Pi=(Q-q_0\id)/(q_1-q_0)$. Its normalized trace $\omega(\Pi)$ is the probability of measuring $\Pi=1$ in the infinite-temperature ensemble. For a finite-chain projector, this equals the dimension of its range divided by the Hilbert-space dimension. Its tail is the tail of $Q$ divided by $|q_1-q_0|$, since $\mathbb E_r\id=\id$. The appearance of the identity in the polynomial is compatible with localization: even the strictly local spin operator $\sigma_1^z$ squares to the identity on the whole chain. The same algebraic identity by itself gives no decay estimate; for the XXX charge, the decay follows from Theorem~\ref{thm:xxxhom}, while Theorem~\ref{thm:xxxprojector} establishes the quadratic identity.

The two sectors can now be specified without an occupation hypothesis. The projector $X_H$ selects charge $Q_H=1/4$ with infinite-temperature probability $3/4$, while the complementary singlet-sector projector $P_{\rm XXX}:=\id-X_H$ selects charge $Q_H=-3/4$ with probability $1/4$ (which agrees with the XXZ singlet-range projector $P$ of Section~\ref{sec:xxzeven} near $b=1$ by Proposition~\ref{prop:xxzresidues}). The Bethe occupation test is given in Section~\ref{sec:bethetowers}.

\subsection{Several XXX boundary spins}\label{sec:multi}
We now extend the transfer derivative to boundaries in which several consecutive spins carry shifted rapidities. Each shifted spin multiplies the fusion scalar by a boundary factor, and we must verify both that the differentiated transfer matrix yields a Hermitian Hamiltonian and that the enlarged boundary cancels the auxiliary components that would otherwise survive arbitrarily far into the bulk. For two boundary spins we carry out both checks and prove the projector identity; Section~\ref{sec:more} constructs the charge and its boundary overlap for longer impurities.

\subsubsection{An integrable exchange triangle}
Give sites $1$ and $2$ rapidities $b_1,b_2$ and set $\theta_j=0$ for $j\ge3$. Grouping both sites into the left reflection gives
\begin{equation}
 K(u)=R_{a2}(u-b_2)R_{a1}(u-b_1)
       R_{a1}(u+b_1)R_{a2}(u+b_2).                         \label{eq:dress2}
\end{equation}
Write $d_{12}=(1-b_1^2)(1-b_2^2)$. Here we use the positive-exchange sign convention of \eqref{eq:homogeneousH} (opposite to $H_N^{\rm P}$ in \eqref{eq:prosenH}). Differentiating \eqref{eq:double} at zero gives the bulk sum $\sum_{j=3}^{N-1}P_{j,j+1}$ and a left term $h_{\rm raw}$, up to an additive constant:
\begin{equation}
 H_{\rm raw}=\tfrac12t_N'(0)t_N(0)^{-1}-\tfrac12\id,\qquad
 h_{\rm raw}=\frac{P_{12}+(1-b_1^2)P_{23}-b_2^2 P_{13}+b_2[P_{23},P_{13}]}{d_{12}}.       \label{eq:raw}
\end{equation}
The derivative of the inner pair produces $(P_{a2}-b_2)P_{a1}(P_{a2}+b_2)$, which accounts for the commutator. For real $b_2$ this last term is anti-Hermitian.

For $|b_1|+|b_2|<1$ define the positive two-spin metric $M=\beta\id-b_2P_{12}$, with $\beta=(1-b_1^2+b_2^2)/2$, and set $S=\sqrt{M}$. Its two eigenvalues before taking the square root are $[(1\mp b_2)^2-b_1^2]/2>0$. The permutation relations give $K(u)^\dagger M=M K(u)$ for real $u$, as well as $[P_{12},P_{23}+P_{13}]=0$ and $\{P_{12},P_{23}-P_{13}\}=0$. Similarity by $S$ therefore replaces $(\beta+b_2P_{12})(P_{23}-P_{13})$ by $\sqrt{\beta^2-b_2^2}(P_{23}-P_{13})$. The resulting local Hermitian Hamiltonian has the real exchanges (Fig.~\ref{fig:triangle}(a))
\begin{align}
 h_{\rm H}&=J_B P_{12}+J_P P_{23}+J_Z P_{13},\qquad J_B=1/d_{12},\nonumber\\
 J_{P,Z}&=\frac{1-b_1^2-b_2^2\ \pm
 \sqrt{(1-(b_1+b_2)^2)(1-(b_1-b_2)^2)}}{2d_{12}},\qquad
 J_P+J_Z+\frac{J_PJ_Z}{J_B}=1 .                             \label{eq:triangle}
\end{align}
In particular, perturbing two sites generates the third edge of the triangle. When $b_2=0$ this edge disappears and $J_P=1$.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{0.47\linewidth}
\centering
\begin{tikzpicture}[
  >=Latex, font=\small,
  spin/.style={circle, draw=figblue!85!black, fill=figblue!12, minimum size=6.0mm, inner sep=0pt, line width=0.75pt, font=\footnotesize\bfseries},
  imp/.style={circle, draw=figred!85!black, fill=figred!14, minimum size=6.0mm, inner sep=0pt, line width=0.8pt, font=\footnotesize\bfseries}
]
\node[anchor=west, font=\bfseries\small] at (-0.4, 2.30) {(a) Integrable exchange triangle};
\node[imp] (s1) at (0.4, 1.32) {1};
\node[imp] (s2) at (0.4, -0.22) {2};
\node[spin] (s3) at (2.10, 0.55) {3};
\node[spin] (s4) at (3.45, 0.55) {4};
\node[spin] (s5) at (4.80, 0.55) {5};
\node[font=\normalsize] at (5.65, 0.55) {$\cdots$};

\draw[line width=1.5pt, figred!85!black] (s1) -- node[left, font=\footnotesize, figred!90!black] {$J_B$} (s2);
\draw[line width=1.1pt, figamber!90!black] (s1) -- node[above, sloped, font=\footnotesize, figamber!90!black] {$J_Z$} (s3);
\draw[line width=1.1pt, figteal!90!black] (s2) -- node[below, sloped, font=\footnotesize, figteal!90!black] {$J_P$} (s3);

\draw[line width=0.9pt, figblue!80!black] (s3) -- node[above, font=\footnotesize] {$1$} (s4);
\draw[line width=0.9pt, figblue!80!black] (s4) -- node[above, font=\footnotesize] {$1$} (s5);
\draw[line width=0.9pt, figblue!80!black] (s5) -- (5.35, 0.55);

\node[font=\scriptsize, figred!85!black] at (0.4, 1.80) {$\theta_1=b_1$};
\node[font=\scriptsize, figred!85!black] at (0.4, -0.70) {$\theta_2=b_2$};
\node[font=\scriptsize, figslate] at (3.45, -0.12) {$\theta_j=0\;(j\ge 3)$};
\node[font=\scriptsize, align=center, figslate] at (2.75, -1.02) {Integrability constraint: $J_P + J_Z + J_PJ_Z/J_B = 1$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{0.50\linewidth}
\centering
\begin{tikzpicture}[>=Latex]
\begin{axis}[
  width=6.4cm, height=5.5cm,
  xmin=0, xmax=1.08, ymin=0, ymax=1.08,
  xlabel={$b_1$}, ylabel={$b_2$},
  xtick={0, 0.25, 0.5, 0.75, 1},
  ytick={0, 0.25, 0.5, 0.75, 1},
  axis lines=left,
  tick label style={font=\footnotesize},
  label style={font=\small},
  title style={font=\bfseries\small},
  title={(b) Real domain ($b_1+b_2<1$)},
  clip=false
]
\addplot[draw=none, fill=figslate!14] coordinates {(0,0) (0.5,0) (0.5,0.5) (0,0.5)} -- cycle;
\addplot[draw=none, fill=figteal!22] coordinates {(0.5,0) (1,0) (0.5,0.5)} -- cycle;
\addplot[draw=none, fill=figteal!22] coordinates {(0,0.5) (0.5,0.5) (0,1)} -- cycle;

\addplot[figslate!85!black, line width=0.9pt] coordinates {(0,1) (1,0)};
\addplot[figred!85!black, dashed, line width=0.9pt] coordinates {(0.5,0) (0.5,0.5)};
\addplot[figred!85!black, dashed, line width=0.9pt] coordinates {(0,0.5) (0.5,0.5)};
\addplot[figblue, line width=2.2pt] coordinates {(0.5,0.008) (1,0.008)};

\addplot[only marks, mark=*, mark size=2.1pt, figred] coordinates {(0.75, 0.1)};
\draw[->, figred!85!black, line width=0.6pt] (axis cs:0.89, 0.28) -- (axis cs:0.77, 0.125);
\node[font=\scriptsize, figred!90!black, anchor=west] at (axis cs:0.88, 0.30) {$(\tfrac34,\tfrac1{10})$};

\node[font=\scriptsize, figslate!90!black, align=center] at (axis cs:0.25, 0.25) {$b_1,b_2\le\tfrac12$\\[-1pt](open)};
\node[font=\tiny, figteal!80!black, align=center] at (axis cs:0.65, 0.22) {Proj.\\[-1pt]$\omega=\tfrac34$};
\node[font=\tiny, figteal!80!black, align=center] at (axis cs:0.17, 0.63) {Projector\\[-1pt]($b_1\leftrightarrow b_2$)};
\node[font=\tiny, figblue, anchor=south] at (axis cs:0.75, 0.015) {single bond};
\node[font=\scriptsize, figslate, rotate=-45] at (axis cs:0.57, 0.56) {$b_1+b_2=1$};
\end{axis}
\end{tikzpicture}
\end{minipage}
\caption{(a)~Interaction geometry of the integrable two-impurity XXX exchange triangle \eqref{eq:triangle} attached to a homogeneous bulk chain. (b)~Positive quadrant of the real Hermitian domain $b_1+b_2<1$; the shaded wings $\max(b_1,b_2)>1/2$ satisfy the sufficient localization criterion \eqref{eq:threshold} of Theorem~\ref{thm:triangle} and Corollary~\ref{cor:triangleprojector}.}\label{fig:triangle}
\end{figure}

\begin{theorem}\label{thm:triangle}
Let $1/2<b_1<1$ and $0\le b_2<1-b_1$. The Hamiltonian with boundary \eqref{eq:triangle} has a conserved, traceless, Hermitian $\mathrm{SU}(2)$ scalar $Q$. Put $z=b_1-1$ and use \eqref{eq:residue} with the transfer matrix of \eqref{eq:dress2} and denominator
\begin{equation}
 \delta_N'(z)=C_{b_1}D_{b_2}(z)(1-z^2)^{2(N-2)}.
\end{equation}
Then $SX_NS^{-1}-3\id/4$ converges to $Q$ with squared error at most $C(N-1)^2\rho^{N-2}$, where $\rho=z^2(z^2+2)/(1-z^2)^2$. Its overlap with the two boundary spins is
\begin{equation}
 c_{12}:=\ip{\sigma_1^z\sigma_2^z}{Q}
 =\frac{(2b_1-1)(1+b_1-b_1^2-b_2^2)}
 {4b_1(b_1^2-b_2^2)((b_1-2)^2-b_2^2)}>0 .                   \label{eq:twoprobe}
\end{equation}
\end{theorem}
\begin{proof}
The shift on site~2 contributes $D_{b_2}$ in place of one homogeneous factor $F$. This multiplies the boundary scalar in \eqref{eq:det} by $D_{b_2}$, leaving the homogeneous bulk factor $F(u)$ unchanged. To see why its simple zero suffices for localization, use the four-dimensional space $U_4=\operatorname{span}(\bar r,w_1,w_2,w_3)$ described explicitly in Appendix~\ref{app:xxx}, and write $W_3=\operatorname{span}(w_1,w_2,w_3)$. The site MPO tensor $M_\xi^\nu$ preserves $W_3\subset U_4$ and acts on $U_4/W_3$ as $\delta_{\nu0}D_\xi(z)$. Direct substitution of the boundary row $k^\mu_{b_1}$ gives
\begin{equation}
 (k^\mu_{b_1}M^\nu_{b_2})|_{U_4}
 =4(1-z)D_{b_1}(z)D_{b_2}(z)\delta_{\mu0}\delta_{\nu0}(1,0,0,0).
 \label{eq:killtwo}
\end{equation}
It follows that \emph{every} undifferentiated boundary row vanishes on $U_4$ at $z$. The two positive metrics of Appendix~\ref{app:metric} give the same tail estimate as in \eqref{eq:matchhom}, with $N-2$ homogeneous sites to the right of the boundary row. Similarity by $S$ costs a fixed factor. Contracting the differentiated identity row with $r=(z+1)\bar r/(1-4z^2)$ gives $3\mathcal C_2'(z)/4$, where $\mathcal C_2(u)=4(1-u^2)D_{b_1}(u)D_{b_2}(u)/(1-4u^2)$. Contracting the two Pauli rows instead gives \eqref{eq:twoprobe}. Similarity preserves the pairing with $P_{12}$ and rotational invariance makes the three Cartesian pairings equal. Positivity follows from $b_2<1-b_1<b_1$.

In finite volume $SX_NS^{-1}$ commutes exactly with $SH_{\rm raw}S^{-1}$. In the half-chain commutator only the omitted bond $P_{N,N+1}$ remains. Its norm in tracial $L^2$ is at most $2\norm{SX_NS^{-1}-\mathbb E_{N-1}(SX_NS^{-1})}_2$, which tends to zero by the tail estimate. Closedness of the generator of the local dynamics proves conservation.
\end{proof}
Coupling a second impurity spin leaves the spectrum of the boundary charge unchanged: the localization proof also supplies the product estimate required for the projector identity.
\begin{corollary}[Projector for the exchange triangle]\label{cor:triangleprojector}
In the parameter range of Theorem~\ref{thm:triangle}, write $Q_\triangle$ for its centered charge and put $X_\triangle=Q_\triangle+3\id/4$. In the tracial algebra of the half-chain,
\begin{equation}
 X_\triangle^\dagger=X_\triangle,\qquad X_\triangle^2=X_\triangle,
 \qquad \omega(X_\triangle)=\tfrac34,\qquad
 Q_\triangle^2+\tfrac12 Q_\triangle-\tfrac3{16}\id=0.           \label{eq:triangleprojector}
\end{equation}
\end{corollary}
\begin{proof}
Let $t(u)=S t_N(u)S^{-1}$ be the transfer matrix in the Hermitian representation of the triangle. The similarity $S$ acts only on the two impurity spins. On the fusion line the scalar amplitude is
\[
 \mathcal C_2(u)=\frac{4(1-u^2)}{1-4u^2}\,D_{b_1}(u)D_{b_2}(u).
\]
Set $z=b_1-1$, $F=F(z)$, and $d_\triangle=\mathcal C_2'(z)=C_{b_1}D_{b_2}(z)$. This derivative is nonzero because $0\le b_2<1-b_1<b_1$ and $D_{b_2}(z)=(b_1^2-b_2^2)((2-b_1)^2-b_2^2)>0$.

To compare the two partial derivatives, write $t=t(z)$, $\bar t=t(z-1)$, with primes at the same respective arguments, and put
\begin{align*}
 X_N^\triangle&=\frac{t'\bar t}{d_\triangle F^{N-2}},&
 Y_N^\triangle&=\frac{t\bar t'}{d_\triangle F^{N-2}},&
 G_N^\triangle&=\frac{t\bar t}{F^{N-2}},&
 M_N^\triangle&=\frac{t'\bar t'}{F^{N-2}}.
\end{align*}
By Theorem~\ref{thm:triangle}, $X_N^\triangle\to X_\triangle$ in $L^2$. Equation~\eqref{eq:killtwo} shows that every undifferentiated triangle row annihilates $U_4$ at $z$. Thus only the decaying quotient contributes to $G_N^\triangle$, and \eqref{eq:metrics} gives $\|G_N^\triangle\|_2\le C\rho^{(N-2)/2}$. In $M_N^\triangle$ the two derivatives can hit the boundary row or the $N-2$ bulk tensors. The word bound \eqref{eq:xxxwordbound} bounds each resulting term uniformly, giving $\|M_N^\triangle\|_2\le C(N-1)^2$. The finite similarity changes these bounds by at most $\|S\|\|S^{-1}\|$.

To differentiate along the fusion line, put $v=u-1$ and form the bulk vectors $\bar r(u),w_a(u)$ of Appendix~\ref{app:xxx} with $z$ replaced by $u$, keeping both impurity parameters fixed. Write $W_3(u)=\operatorname{span}\{w_a(u)\}$. In the basis of \eqref{eq:localfold}, ordinary Pauli multiplication gives
\begin{align*}
 k_{b_1}^{\mu}W_3(u)&=0,&
 k_{b_1}^{\mu}\bar r(u)&=4(1-u)D_{b_1}(u)\delta_{\mu0},\\
 M_{b_2}^{\nu}W_3(u)&\subset W_3(u),&
 M_{b_2}^{\nu}\bar r(u)&=\delta_{\nu0}D_{b_2}(u)\bar r(u)\pmod{W_3(u)} .
\end{align*}
For example, expanding $K_{a1}(u)$ from \eqref{eq:xxxk} in Pauli matrices gives identity coefficient $u^2+u+1-b_1^2$ and each spin coefficient $u$. Contracting the two rows at $u$ and $u-1$ with $\bar r(u)$ gives the first-line scalar. The second line is the same one-site multiplication with the bulk tensor of \eqref{eq:localfold}. The leading closing vector is $(1+u)\bar r(u)/(1-4u^2)$, so composing the two lines gives exactly $\mathcal C_2(u)\id$ for the full boundary. The closing error lies in the same contractive space $W_{12}(u)$ as in Appendix~\ref{app:xxxproduct}. Differentiation on the fusion line costs at most $N-2$ bulk insertions and derivatives of the finite endpoints, so the error still tends to zero. Differentiating the normalized product at $z$ now gives
\[
 d_\triangle(X_N^\triangle+Y_N^\triangle)
 -(N-2)\frac{F'(z)}{F}G_N^\triangle\ \longrightarrow\ d_\triangle\id
 \qquad\text{in }L^2 .
\]
It follows that $Y_N^\triangle\to\id-X_\triangle$. Commutativity of the transfer matrices and their derivatives gives
\[
 X_N^\triangle Y_N^\triangle
   =d_\triangle^{-2}G_N^\triangle M_N^\triangle,\qquad
 \|X_N^\triangle Y_N^\triangle\|_1
   \le C(N-1)^2\rho^{(N-2)/2}\longrightarrow0 .
\]
By tracial H\"older continuity the left side of the identity converges in $L^1$ to $X_\triangle(\id-X_\triangle)$. This proves idempotence. Theorem~\ref{thm:triangle} gives Hermiticity and $\omega(Q_\triangle)=0$, so $X_\triangle$ is a bounded orthogonal projector with normalized trace $3/4$. Substituting $Q_\triangle=X_\triangle-3\id/4$ gives \eqref{eq:triangleprojector}.
\end{proof}
The triangle charge takes the values $1/4$ and $-3/4$ with probabilities $3/4$ and $1/4$, respectively, at infinite temperature. The argument determines the invariant sectors from the charge itself. The Bethe-tower occupation conjecture discussed in Section~\ref{sec:bethetowers} (Conjecture~\ref{conj:xxxoccupation}) concerns the single modified bond.

Inside the real triangle domain the existence condition has a simple physical form (Fig.~\ref{fig:triangle}(b)). Interchanging the two rapidities leaves the Hermitian exchanges unchanged. Since at most one $b_r^2$ exceeds $1/4$, using $J_PJ_Z=J_B^2b_1^2b_2^2$ in \eqref{eq:triangle} gives
\begin{equation}
 \max(|b_1|,|b_2|)>\tfrac12
 \quad\Longleftrightarrow\quad
 3J_B^2>4J_B(J_P+J_Z)+16J_PJ_Z.                              \label{eq:threshold}
\end{equation}
This is a sufficient criterion for the charge. On the single perturbed bond it reduces to $J_B>4/3$. Indeed the homogeneous-bulk one-impurity Hamiltonian obtained from \eqref{eq:xxxk} has left exchange $J_B=1/(1-b^2)$, with all bulk exchanges equal to one. For $b_1=3/4$, $b_2=1/10$, for example, the bulk squared-error factor is $11/75$.

There is also a directly Hermitian chiral family. With $b_1=b\in(1/2,1)$ and $b_2=\ii c$, $c\in\mathbb R$, the boundary interaction is
\begin{equation}
 h_{\rm ch}=\frac{P_{12}+(1-b^2)P_{23}+c^2P_{13}+\ii c[P_{23},P_{13}]}{(1-b^2)(1+c^2)} .
\end{equation}
The last numerator term is $(c/2)\boldsymbol{\sigma}_1\cdot(\boldsymbol{\sigma}_2\times\boldsymbol{\sigma}_3)$. The palindromic boundary is Hermitian at real $u$. Equation~\eqref{eq:killtwo} still holds and \eqref{eq:twoprobe}, with $b_2^2=-c^2$, is positive for every finite $c$.

\subsubsection{A fixed number of boundary sites}\label{sec:more}
Starting with either Hermitian representative on sites $1,2$, choose inhomogeneities on sites $j=3,\ldots,p$ of the form $\theta_j=\xi_j=\ii c_j$, with $p$ fixed and $c_j$ real and finite. Absorb each of these sites in turn by replacing $K$ by $R_{aj}(u-\xi_j)K(u)R_{ja}(u+\xi_j)$. For real $u$ each new pair is adjoint, and $K(0)$ acquires the positive factor $1+c_j^2$. The logarithmic derivative again gives a local Hermitian Hamiltonian. Its boundary interaction is supported on sites $1,\ldots,p+1$.

The boundary factor in the fusion scalar acquires one factor per further shifted spin, $D_{\xi_j}(z)>0$. There are $N-p$ homogeneous factors $F$. Each site MPO tensor preserves $W_3\subset U_4$. Thus \eqref{eq:killtwo} still cancels the unwanted component and the bulk rate is unchanged. Nontriviality survives the enlargement as well. Taking the normalized trace on a new spin inserts $M_\xi^0$. At $(u,v)=(z,z-1)$ its action and the derivative of its first factor obey
\begin{align}
 M_\xi^0\bar r&=D_\xi(z)\bar r,\nonumber\\
 (\partial_1 M_\xi^0)\bar r
 &=\big[2z^3-z^2-2z+1-(2z+1)\xi^2\big]\bar r.                \label{eq:extra}
\end{align}
These two scalar identities follow from the one-site Pauli action \eqref{eq:localfold}. In the contraction for a probe on spins~1 and~2, a derivative on one of the further shifted sites is killed by \eqref{eq:killtwo}. The other insertions carry the product of the $D_{\xi_j}$, which cancels the denominator. Consequently the mean $3/4$ and the nonzero boundary overlap \eqref{eq:twoprobe} persist for every fixed number $p$ of boundary spins. This produces physical multisite perturbations with specified integrable couplings. The argument after Eq.~\eqref{eq:metrics} in Appendix~\ref{app:metric} shows that the charge has a positive tail at every finite distance for each of these boundaries.

\section{One XXZ boundary spin from free fermions to the Ising limit}\label{sec:xxzimp}

We now extend Prosen's boundary-impurity construction to the anisotropic XXZ spin chain, varying the bulk anisotropy $\Delta\ge 0$ together with a single integrable end bond. In the gapped easy-axis regime ($\Delta>1$), the homogeneous XXZ chain is already known to possess Fendley's spin-flip odd strong zero mode. This raises two natural questions: first, whether an anisotropic counterpart of Prosen's spin-flip even boundary projector exists across the XXZ phase diagram; and second, whether it can genuinely coexist at the same boundary with Fendley's odd strong zero mode for $\Delta>1$. Below we introduce the integrable end bond, construct both boundary charges, compare with the free-fermion limit, and map out the regions where each charge appears.

\subsection{The integrable end bond}\label{sec:xxzH}
On sites $1,\ldots,N$ choose $\theta_1=d$ and $\theta_j=0$ for $j\ge2$. With a free left reflection, the two factors on spin~1 in \eqref{eq:foldfirstsite} give $K_d$. In the symmetric gauge we use
\begin{equation}
 R_\eta(u)=
 \begin{pmatrix}
 \sinh(\eta+u)&0&0&0\\
 0&\sinh u&\sinh\eta&0\\
 0&\sinh\eta&\sinh u&0\\
 0&0&0&\sinh(\eta+u)
 \end{pmatrix},\qquad
 K_d(u)=R_\eta(u-d)R_\eta(u+d).
 \label{eq:xxzoned}
\end{equation}
Here $K_d$ acts on the auxiliary spin and site~1. We close the other end with a free auxiliary trace. Write $\Delta=\cosh\eta$, take $J>0$, and suppress additive energy constants. The regular logarithmic derivative gives
\begin{align}
 H_N(d)&=J_\perp(\sigma_1^x\sigma_2^x+\sigma_1^y\sigma_2^y)+J_z^{\rm e}\sigma_1^z\sigma_2^z \nonumber\\
 &\quad+J\sum_{j=2}^{N-1}(\sigma_j^x\sigma_{j+1}^x+\sigma_j^y\sigma_{j+1}^y+\Delta \sigma_j^z\sigma_{j+1}^z),\nonumber\\
 \frac{J_\perp}{J}&=\frac{\sinh^2\eta\,\cosh d}{\sinh^2\eta-\sinh^2 d},\qquad
 \frac{J_z^{\rm e}}{J}=\frac{\sinh^2\eta\,\Delta}{\sinh^2\eta-\sinh^2 d}.
 \label{eq:xxzbond}
\end{align}
At $d=0$ we recover $J_\perp=J$ and $J_z^{\rm e}=J\Delta$, so the first bond has the bulk exchange. An optional longitudinal field gives $H_N(d,h_z)=H_N(d)+h_z \sigma_1^z$; we take $h_z=0$ in constructing the two conserved charges below, and treat nonzero $h_z$ in Section~\ref{sec:xxzfree} and Appendix~\ref{sec:fieldmagnons}. To obtain the end exchange, use $K_d(0)=h(d)\id$, where $h(u)=\sinh(\eta+u)\sinh(\eta-u)$, and insert $K_d'(0)/h(d)$ in the double row. This is the impurity of Ref.~\cite{KattelXXZ}. Fendley, Gehrmann, Vernier and Verstraete treat the integrable XYZ impurity, including the simplification to a two-site interaction when it is at the end \cite[Sec.~3.2]{XYZimpurity}. We use the XXZ specialization to compare localized conserved operators.

On the antiferromagnetic impurity branch ($J_\perp>0$, $J_z^{\rm e}\ge 0$, with $J_z^{\rm e}=0$ at the free-fermion endpoint $\Delta=0$) we set $d=b\eta$ with $0\le b<1$. In the easy-axis regime $\eta>0$. In the easy plane put $\eta=\ii\gamma$, $d=\ii\beta$, $\beta=b\gamma$ and $0<\gamma<\pi/2$; the matrix entries become real after removing a common phase (equivalently, writing sines of the real rapidities). At $\Delta=0$ use $\gamma=\pi/2$. Taking $\eta\to0$ at fixed $b$ gives $J_\perp/J=J_z^{\rm e}/J=(1-b^2)^{-1}$, recovering the XXX ratio of \eqref{eq:prosenlogH} (with opposite overall Hamiltonian sign). The pole $b=1$ has no finite Hamiltonian in these units. At zero field the Hamiltonian commutes with global spin reversal $F_N=\prod_{j=1}^N \sigma_j^x$, whose conjugation action on the half-chain we denote by $\mathcal F$.

\subsection{The odd charge throughout the easy-axis regime}\label{sec:xxzodd}

For $\Delta>1$ the homogeneous half-chain has Fendley's normalized left charge $\Psi_0$ (the unit-square involution $\Psi_{\rm o}$ of \eqref{eq:oddmechanism}, matching $\Phi(\Delta^{-1},\Delta^{-1})$ in Appendix~\ref{app:xxxlimit}), with $\Psi_0^2=\id$ and $\mathcal F(\Psi_0)=-\Psi_0$. Decompose it at its first spin,
\[
 \Psi_0=\id_1 A_0+\sigma_1^x A_x+\sigma_1^y A_y+\sigma_1^z A_z,\qquad
 r=\Delta^{-2},\qquad D=\cosh d .
\]
The $A_\mu$ act on sites $2,3,\ldots$. Shifting the rapidity of spin~1 rescales the four coefficients in its local Pauli basis. In the half-chain of \eqref{eq:xxzbond} the normalized conserved operator is
\begin{equation}
 \Psi_d=\frac{D^2\id_1 A_0+D(\sigma_1^x A_x+\sigma_1^y A_y)+\sigma_1^z A_z}
                   {1+r(D^2-1)} .
 \label{eq:xxzodd}
\end{equation}

To derive the insertion, orient the double row as in \eqref{eq:xxzoldk} of Appendix~\ref{app:halfperiod}, placing the tuned boundary $K^-$ at the distant end (site~$N$) and reversing the site ordering so that site~1 sits adjacent to the free closing trace $K^+$:
\[
 t_N^{\rm odd}(u)=\Tr_a\!\left[K_a^+(u)\,
 R_{a1}(u-d)R_{a2}(u)\cdots R_{aN}(u)\,K_a^-(u)\,
 R_{Na}(u)\cdots R_{2a}(u)R_{1a}(u+d)\right].
\]
At $u_*=\ii\pi/2$ the inner block reaching site~1 is proportional to $\sigma_a^z$. Direct multiplication gives
\[
 R_\eta(u_*-d)\sigma_a^z R_\eta(u_*+d)=-h_*\sigma_a^z,\qquad
 h_*=\cosh(\eta+d)\cosh(\eta-d)=\Delta^2+D^2-1 .
\]
For an insertion differentiated further inside, the outer operation is the auxiliary trace of $R_\eta(u_*-d)(\,\cdot\,)R_\eta(u_*+d)$. Multiplying the four-by-four matrices shows that, relative to $d=0$, its identity coefficient acquires $D^2$ and its transverse coefficients acquire $D$, while its action on $\sigma_a^z$ has zero auxiliary trace. Differentiating the outer pair on $\sigma_a^z$ supplies the physical $\sigma_1^z$ term with its homogeneous coefficient. Dividing by the relative propagation factor $h_*/\Delta^2$ gives \eqref{eq:xxzodd}. The finite derivative commutes with the Hamiltonian with the tuned distant end; removing that end changes the commutator only by a distant local term that vanishes with the exponential tail. This procedure supplies an odd half-chain charge even though every derivative of the finite double row with two spin-flip invariant ends is even.

One can check the normalization without another transfer calculation. Separating the first spin in Fendley's expansion \eqref{eq:xyzlimexpansion} (Appendix~\ref{app:xxxlimit}) gives $A_0=r\Psi_{\rm tail}$, where $\Psi_{\rm tail}$ is the translated unit involution, and $A_z=(1-r)\id$. The scalar coefficient of $\Psi_0^2=\id$ then gives $A_x^2+A_y^2=2r(1-r)\id$. The $\sigma_1^x,\sigma_1^y$ coefficients imply $\{A_0,A_x\}=\{A_0,A_y\}=0$ since $A_z$ is scalar, while the $\sigma_1^z$ coefficient gives $2A_zA_0+\ii[A_x,A_y]=0$. In the square of the numerator of \eqref{eq:xxzodd} both terms in this last equation acquire the same factor $D^2$, and the scalar part is $D^4r^2+2D^2r(1-r)+(1-r)^2=[1+r(D^2-1)]^2$, proving $\Psi_d^2=\id$. The local change preserves odd parity and the exponential tail at any fixed finite $d$. For real $d$ it is invertible on the first-site coefficients. The same local matrix calculation extends to a weaker massive end bond with $d=\ii\theta$ and $0<\cos\theta\le1$, where $D=\cos\theta$ and the denominator $1-r\sin^2\theta$ stays positive. At $\cos\theta=0$ the transverse end exchange vanishes and $\sigma_1^z$ is exactly conserved.

As $\Delta\downarrow1$ at fixed $b$, $D\to1$ and the normalized odd mode loses its weight on every fixed interval, as analysed in Appendix~\ref{app:xxxlimit}. For $0<\Delta<1$ the formal homogeneous $\sigma_j^z$ coefficients grow as $\Delta^{-2(j-1)}$, so the same expansion fails to define the normalized $z$-ordered mode. At the other end of the interpolation, $\Delta\to\infty$ at fixed $0\le b<1$, the transverse part of \eqref{eq:xxzodd} vanishes in $L^2$ and $\Psi_d\to \sigma_1^z$. After dividing \eqref{eq:xxzbond} by $J\Delta$, the limiting Hamiltonian is the classical Ising chain, which conserves every diagonal local observable.

\subsection{The even singlet projector and its localization threshold}\label{sec:xxzeven}

Rather than repeating the sixteen-dimensional MPO analysis of Section~\ref{sec:xxx} at nonzero anisotropy, we construct the even XXZ projector directly from the transported range of $K_d$ at the singlet rapidity $z=d-\eta$. This geometric construction modifies a single distant bond at finite $N$ to maintain exact conservation, and in exchange reduces the locality estimate to an elementary $2\times 2$ matrix recursion that covers the entire range $0\le\Delta<\infty$---including the free-fermion point $\Delta=0$, where the partial transfer derivative of Section~\ref{sec:xxzresidue} becomes singular.

Since $R_\eta(-\eta)$ is proportional to the singlet projector, $K_d(z)$ has range $P^-_{12}=(\id-\sigma_1^x\sigma_2^x-\sigma_1^y\sigma_2^y-\sigma_1^z\sigma_2^z)/4$ after identifying the auxiliary spin with site~2. Write $\check R=P_{\rm swap}R_\eta$. Passing the auxiliary spin through the bulk transports this range by ordinary invertible matrices. Define
\begin{align}
 G_{j,j+1}&=\check R_{j,j+1}(z),\qquad U_N=G_{N-1,N}\cdots G_{2,3},
                  \qquad U_2=\id,\nonumber\\
 B_N&=U_NP^-_{12}U_N^{-1},\qquad
 P_N=\text{orthogonal projector onto }\operatorname{ran} B_N .
 \label{eq:xxzrange}
\end{align}
All unspecified tensor factors carry identities, and any scalar multiple of $G$ gives the same operators. The operator $B_N$ is an idempotent (generally oblique), while $P_N$ is a spin-flip even orthogonal projector of rank $2^{N-2}$.

\begin{theorem}[An XXZ impurity projector]\label{thm:xxzeven}
For \eqref{eq:xxzbond} on the antiferromagnetic branch, $1/2<b<1$ and $0\le\Delta<\infty$, the $P_N$ converge in normalized $L^2$ to a conserved orthogonal projector $P$ with $\omega(P)=1/4$ and $\mathcal F(P)=P$. Its centered part is exponentially localized at the impurity. For $\Delta>1$ the same half-chain supports the odd involution \eqref{eq:xxzodd}.
\end{theorem}
\begin{proof}
\emph{Step 1: Exact finite-chain conservation with a modified distant bond.}
For $N\ge3$, set the inhomogeneity at the last physical site in \eqref{eq:double} to $z$ and call the resulting transfer matrix $\widetilde t_N$. At $u=z$ the outgoing last $R(0)$ is a swap; moving it through the trace leaves the closed scalar $\sinh(\eta+2z)+\sinh\eta$ times the regularity factor $\sinh\eta$. The remaining palindrome is $U_N K_d(z)_{12} U_N^\dagger$, up to a common real scalar in the trigonometric convention, whose range is exactly \eqref{eq:xxzrange}. These scalar factors are nonzero in the stated open interval. The Hamiltonian $\widetilde H_N$ from the regular point differs from $H_N(d)$ only near the last site: moving the last evaluation spin to the closing boundary dresses that free end by a single $R$ pair, giving the same real two-site couplings \eqref{eq:xxzbond} there with shift $z$. Thus $\widetilde H_N$ is self-adjoint and preserves the range of $\widetilde t_N(z)$, so $[\widetilde H_N,P_N]=0$. The rational statement follows by using $R(u)=u\id+P_{\rm swap}$ and $z=b-1$ in the same operations.

\emph{Step 2: Exact $2\times 2$ Pauli-weight recursion.}
Expand $B_N$ in orthonormal Pauli words. Let $w_\perp$ be the sum of coefficient moduli squared of the words ending on the last site in $\sigma^x$ or $\sigma^y$, and $w_z$ the corresponding sum for $\sigma^z$. A word ending in the identity stays fixed when the next $G$ is conjugated through it. For a nonidentity endpoint, the two new weights satisfy the exact recursion
\begin{align}
 \begin{pmatrix}w_\perp\\w_z\end{pmatrix}_{N+1}
 &=W\begin{pmatrix}w_\perp\\w_z\end{pmatrix}_N,\quad
 W=\begin{pmatrix}
 a+2\Delta^2a^2&2a(1+a)\\
 \Delta^2a(1+a)&a^2
 \end{pmatrix},\qquad a=\frac{\sinh^2 z}{\sinh^2\eta-\sinh^2z}.
 \label{eq:xxzW}
\end{align}
For imaginary rapidities use the ratio of the corresponding sine squares; in the rational limit $a=(b-1)^2/[1-(b-1)^2]$. To verify \eqref{eq:xxzW}, write $G$ up to scale as $\exp[A(\sigma^x\sigma^x+\sigma^y\sigma^y)+B\sigma^z\sigma^z]$. Its three commuting Pauli products give $\sinh^2(2A)=a$ and $\sinh^2(2B)=\Delta^2a$ by taking ratios of the singlet, symmetric and parallel-spin eigenvalues in \eqref{eq:xxzoned}. Conjugating a Pauli that anticommutes with one such product $S$ gives $\cosh(2A)O+\sinh(2A)SO$ for the exponent $AS$, and squaring the coefficients yields the two columns of $W$. Simultaneous conjugation on both spins by $\sigma^x$ and by $\sigma^z$ preserves $G$, so the output Pauli pair uniquely fixes the input Pauli character and coefficients from distinct input endpoints do not interfere.

The localization threshold is the Perron crossing of the nonnegative matrix $W$. Direct factorization gives
\[
 \det(\id-W)=(1+a)[1-(1+2\Delta)a][1+(2\Delta-1)a].
\]
The entries increase with $a$, and the first positive crossing occurs at $a=(1+2\Delta)^{-1}$. For $\Delta=0$ the diagonal entries of the triangular matrix are $a,a^2$ and the same strict criterion holds. Substituting $z=(b-1)\eta$ gives $b>1/2$ on the stated branch. For any $\sqrt{\rho(W)}<q<1$, \eqref{eq:xxzW} bounds the endpoint norm by $Cq^N$. Since only this endpoint changes in $B_{N+1}-B_N$ and the local conjugation has fixed norm, we obtain $\|B_{N+1}-B_N\|_2\le C' q^N$.

\emph{Step 3: Convergence of the orthogonal projectors and conservation.}
Orthogonal range projectors inherit this bound even when the oblique idempotents have large norm. Since $B_NP_N=P_N$ and $(\id-P_{N+1})B_{N+1}=0$, the norm of $(\id-P_{N+1})P_N$ is bounded in $L^2$ by $\|B_N-B_{N+1}\|_2$. Interchanging the lengths bounds the opposite off-diagonal block, so $\|P_N-P_{N+1}\|_2^2\le 2\|B_N-B_{N+1}\|_2^2$. Summation gives $\|P-P_N\|_2\le C''q^N$. Uniform boundedness preserves self-adjointness and idempotence in the limit, and the trace remains $1/4$. The omitted right bond and the change from $\widetilde H_N$ to $H_N$ have commutators bounded by a constant times $\|P_N-P_{N-2}\|_2$; closedness of the half-chain generator gives conservation. A strictly finite support would force $P$ to commute successively with both transverse Pauli matrices on its last site, by taking its commutator with the next exchange bond; only scalars pass this test down to site~1, so $P-\id/4$ has a positive tail at every finite distance.
\end{proof}

In physical units the threshold on this branch is
\begin{equation}
 \left(\frac{J_\perp}{J}\right)_{\!c}
 =\frac{\sqrt{2}(1+\Delta)^{3/2}}{1+2\Delta}.
 \label{eq:xxzcritical}
\end{equation}
It gives $\sqrt2$ at the free point and $4/3$ at XXX, with a shallow minimum $3\sqrt3/4$ at $\Delta=1/2$. At equality the endpoint estimate ceases to contract; for interacting chains this does not exclude every other construction at or below the threshold. On the real easy-axis continuation past the pole $d=\eta$, the same proof uses $|d-\eta|<\eta/2$ and gives the even projector for $\eta<d<3\eta/2$ with ferromagnetic end exchange ($J_\perp,J_z^{\rm e}<0$). The odd calculation also applies there. The two localization intervals agree with the antiferromagnetic and ferromagnetic bound-mode intervals obtained from the massive-chain spectrum in Ref.~\cite[Sec.~IV]{KattelXXZ}. Equality of the intervals gives a test of the assignment, though it does not by itself determine which Bethe states lie in the range of $P$.

\subsection{Comparison with the partial transfer derivative}\label{sec:xxzresidue}

For the free-ended double row $t_N(u)$ of \eqref{eq:xxzoned} we can also form the derivatives of Section~\ref{sec:prosenframework}. Use raw hyperbolic weights, or the corresponding sine weights throughout. Crossing gives $t_N(u-\eta)=t_N(-u)$ in this free-end normalization. Contracting the auxiliary singlet in the first fusion relation gives
\begin{align}
 \delta_N(u)&=C_d(u)h(u)^{2(N-1)},\nonumber\\
 C_d(u)&=\frac{4h(u)\cosh^2u}{\sinh(\eta+2u)\sinh(\eta-2u)}
     \prod_{\epsilon,\epsilon'=\pm1}\sinh(\eta+\epsilon u+\epsilon'd).
 \label{eq:xxzdet}
\end{align}
Each homogeneous site contributes two unitarity scalars $h(u)$. The four shifted weights are the two unitarity scalars at site~1, and the prefactor is the singlet contraction of the free boundaries \cite{Fusion,YangFusion}. For $0<\Delta$, $1/2<b<1$, this determinant has a simple zero at $z=d-\eta$ (in rational units at XXX). Define
\begin{equation}
 X_N=\frac{t_N'(z)t_N(-z)}{\delta_N'(z)},\qquad
 Y_N=-\frac{t_N(z)t_N'(-z)}{\delta_N'(z)}.
 \label{eq:xxzderivatives}
\end{equation}
The minus sign comes from differentiating the crossed argument. In the sine convention the same change of spectral variable is made in numerator and denominator. At $\Delta=0$ a second factor vanishes at $z$ and \eqref{eq:xxzderivatives} is singular; the rank construction and the fermion calculation below remain regular there.

\begin{proposition}\label{prop:xxzresidues}
For each fixed $0<\Delta<\infty$, the limits of \eqref{eq:xxzderivatives} equal $\id-P$ and $P$, respectively, for $b<1$ sufficiently close to one. In this region the limits hold in operator norm.
\end{proposition}
\begin{proof}
\emph{Step 1: Sum of the derivatives.}
In the exact fusion relation divide the product by $h(u)^{2(N-1)}$. Each bulk leg of the fused spin-one row contains the compression of $R_{aj}(u)R_{cj}(u-\eta)/h(u)$ to the symmetric auxiliary pair $a,c$, or the corresponding reversed product. At $u=0$ both compressions vanish because the regular swap moves the antisymmetric factor $R(-\eta)$ into the symmetric auxiliary pair. In a fixed neighbourhood of zero their norms are bounded by some $q_{\rm f}<1$. Differentiating the fused row inserts one derivative into at most $2(N-1)$ legs and two boundary tensors. The remainder and its derivative are therefore $O(Nq_{\rm f}^{\,2(N-1)-1})$, with constants at fixed $d,\eta$. The differentiated normalization contributes at most another factor of $N$ times the vanishing normalized product at $z$. This proves $X_N+Y_N\to\id$ for $z$ in that neighbourhood and $C_d'(z)\ne0$.

\emph{Step 2: Support estimates.}
Write $G_\pm=\check R(\pm z)/\sqrt{h(z)}$ with real weights and signs such that $G_-=G_+^{-1}$ and $G_+$ is positive, and let $k=\|G_+\|\,\|G_+^{-1}\|$. For a positive matrix with this condition number, $\|\Ad_{G_+}-1\|_{\infty\to\infty}\le k-1$, which follows by integrating conjugation by $G_+^t$ and centering $\log G_+$ by a scalar. Since $B_{N-1}$ commutes with the new last gate, each new increment of $B_N$ is bounded by $k-1$ times the preceding one. The off-diagonal block estimate in the proof of Theorem~\ref{thm:xxzeven} applies in operator norm as well, giving $\|P_{N+1}-P_N\|\le C(k-1)^{N-2}$ when $k-1<1$.

Closing the auxiliary spin last expresses $t_N(\pm z)/h(z)^{N-1}$ as the ordinary last-site trace of $U_\pm K_d(\pm z)_{12}U_\pm^\dagger$, where $U_\pm$ is the product of $N-1$ gates $G_\pm$ on bonds $(2,3),\ldots,(N,N+1)$ before tracing out the last spin. At $z$ the range of this untraced operator is $P_{N+1}$. At $-z$ the singlet is the kernel of $K_d(-z)$ and its triplet block is invertible; since $U_-=U_+^{-\dagger}$, its transported range is exactly $\id-P_{N+1}$. Inserting $P_N$ instead incurs the preceding exponentially small error. The norm of each normalized row is bounded by $C\|G_\pm\|^{2(N-1)}$, and differentiating one row costs at most an additional factor $C N$ at fixed parameters. Thus
\[
 \|X_NP_N\|+\|Y_N(\id-P_N)\|
     \le C N\big[(k-1)k^2\big]^{N-2}.
\]
As $z\to0$, $G_+\to\id$ and $k\to1$, so this bound and the fused-row bound hold simultaneously on an open interval. Together with $X_N+Y_N\to\id$ they give $X_N\to\id-P$ and $Y_N\to P$. For the rational point the same proof uses $R(u)=u\id+P_{\rm swap}$ in units of the crossing shift. As an example of the norm estimates, at $\eta=1$, $d=0.9$ the larger of the two compressed bulk-leg norms is below $0.23$ and $(k-1)k^2<0.38$.
\end{proof}

Theorem~\ref{thm:xxzeven} proves localization of the even projector all the way to $b>1/2$. Proposition~\ref{prop:xxzresidues} gives a sufficient subregion for identifying it with the complementary free-ended derivative. To test the identification away from the strong-coupling limit, we contracted $t_N,t_N'$ from \eqref{eq:xxzoned} and orthogonalized the columns of $U_N$ acting on a singlet at sites $1,2$, independently in each magnetization sector. Table~\ref{tab:xxzchecks} compares the two operators on the full Hilbert space. Extension of their equality to the entire interacting localization interval remains open. At XXX, Theorems~\ref{thm:xxxhom} and~\ref{thm:xxxprojector} already prove the projector identity for the canonical derivative itself on that full interval.

\begin{table}[htbp]
\centering\small
\caption{Canonical derivative and independently constructed singlet range at $b=3/4$. The chain contains $N$ spins. All norms use the normalized trace.}\label{tab:xxzchecks}
\begin{tabular}{@{}c cc cc@{}}
\toprule
&\multicolumn{2}{c}{$\eta=1$ (easy axis)}&
 \multicolumn{2}{c}{$\eta=\ii/2$ (easy plane)}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$N$&$\|X_N^2-X_N\|_2$&$\|X_N+P_N-\id\|_2$&
$\|X_N^2-X_N\|_2$&$\|X_N+P_N-\id\|_2$\\
\midrule
6  & $2.77\times10^{-4}$&$1.11\times10^{-3}$&$2.83\times10^{-4}$&$1.11\times10^{-3}$\\
8  & $8.70\times10^{-6}$&$1.58\times10^{-4}$&$8.95\times10^{-6}$&$1.60\times10^{-4}$\\
10 & $2.55\times10^{-7}$&$2.30\times10^{-5}$&$2.64\times10^{-7}$&$2.34\times10^{-5}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Free fermions, with and without a boundary field}\label{sec:xxzfree}

At $\Delta=0$ the Jordan--Wigner transformation gives a one-particle hopping problem on $j=1,2,\ldots$. In units of the bulk hopping let $s=J_\perp/J>0$ be the first hopping and let $v$ be an optional on-site potential at site~1, produced by a longitudinal end field. For $v=0$ on our integrable branch $s=1/\cos\beta$. A bound orbital of energy $E$ has amplitude proportional to $r^{j-2}$ for $j\ge2$, where
\begin{equation}
 E=r+r^{-1},\qquad E-v=s^2r,\qquad |r|<1 .
 \label{eq:freefield}
\end{equation}
These follow by matching the bulk recurrence and the equations at sites 1 and 2. Thus $v=r^{-1}+(1-s^2)r$, decreasing on each of the intervals $(-1,0)$ and $(0,1)$. Its one-sided values at $r=\pm1$ give the exact number of normalizable orbitals,
\begin{equation}
 N_{\rm b}(s,v)=\boldsymbol{1}_{\{v>2-s^2\}}
                 +\boldsymbol{1}_{\{v<s^2-2\}}.
 \label{eq:freefieldcount}
\end{equation}
The first term counts the orbital above the band, the second the orbital below. Equality produces a band-edge resonance. Thus a field can leave zero, one or two bound orbitals. At $v\ne0$ spin reversal takes the Hamiltonian to the one with field $-v$, up to a scalar. Odd and even then compare operators in two different Hamiltonians.

Kattel, Tang, Pixley and Andrei obtained the zero-field threshold $s=\sqrt2$ from the impurity spectrum and studied the resulting screening and thermodynamics \cite{KattelXX}. Here the one-particle spectrum also determines the invariant tracial observables. At $v=0$ there are no bound orbitals for $s\le\sqrt{2}$. In this case there is also no nonconstant conserved observable in tracial $L^2$ on the half-chain. To see the stronger statement, the one-particle resolvent at site~1 is $[E-v-s^2 m(E)]^{-1}$, with $m(E)=(E-\sqrt{E^2-4})/2$ on the physical sheet. Its spectral measure consists of an absolutely continuous band and any poles counted in \eqref{eq:freefieldcount}. A threshold singularity is integrable. Site~1 is cyclic for $s>0$. Consequently, in the absence of poles, all one-particle matrix elements of time evolution vanish at long times. Wick's rule then makes centered tracial correlations of local fermion polynomials tend to zero. These polynomials are dense because the Jordan--Wigner string starts at the boundary. The trace dynamics is mixing, which excludes any centered nonzero invariant vector.

For $s>\sqrt2$ the two orbitals have $r_\pm=\pm(s^2-1)^{-1/2}$ and $E_\pm=\pm s^2/\sqrt{s^2-1}$. Let $n_\pm$ be their occupations. The projector of Theorem~\ref{thm:xxzeven} has the explicit form
\begin{equation}
 P=n_-(\id-n_+).
 \label{eq:freePsinglet}
\end{equation}
To verify it, put $x=\beta-\pi/2$. After division by $\cos x$, $\check R(x)$ in the real sine convention is the fermionic second quantization of the two-by-two matrix with diagonal entries $\sec x$ and off-diagonal entries $\tan x$. Its determinant is one. The starting singlet occupies $(e_1-e_2)/\sqrt2$ and leaves $(e_1+e_2)/\sqrt2$ empty, where $e_j$ is the site orbital. An invertible one-particle transformation $u$ sends an occupied constraint to $u(e_1-e_2)$ and an empty constraint to $u^{-\dagger}(e_1+e_2)$. The resulting vectors remain orthogonal. Iterating the gates in \eqref{eq:xxzrange}, the occupied orbital has ratio $-\sec x$ between its site-2 and site-1 amplitudes and successive bulk ratio $\tan x=-\cot\beta$. For the empty orbital the two ratios are $\sec x$ and $-\tan x$. Apart from the last site of a finite chain these are precisely the two wave functions from \eqref{eq:freefield}. They converge in one-particle norm when $|\cot\beta|<1$, proving \eqref{eq:freePsinglet}.

Spin reversal acts on the occupations as $n_\pm\mapsto\id-n_\mp$. Thus $P$ is even and has trace $1/4$. The same orbitals also give the odd conserved observable $n_++n_--\id$, whose spectrum includes zero. In fact no odd \emph{involution} is possible here. The absolutely continuous subspace is mixing by the preceding Wick argument. Factoring off the two bound orbitals, every invariant observable therefore belongs to the commutant of their Hamiltonian in the four-dimensional bound-state Fock space. Its two single-occupation energy eigenspaces are each one-dimensional and preserved by spin reversal. An odd Hermitian conserved observable must vanish on both, which precludes unit square. The number of bound orbitals counts physical levels. Polynomials in their occupations already give several conserved observables.

\subsection{Where the two charges occur}\label{sec:xxzphases}

For $1<\Delta<\infty$ and $1/2<b<1$, the two boundary charges coexist at the left end (with $\Psi_d$ and the centered projector $P-\id/4$ both satisfying the mode definition \eqref{eq:modedef}). Section~\ref{sec:onemagnonreadout} identifies their orbitals explicitly: the odd sign detects the orbital with tail $\Delta^{-(j-1)}$, whereas the even projector selects an impurity orbital with alternating amplitudes. Table~\ref{tab:xxzphases} summarizes what is established on the field-free antiferromagnetic branch. A Perron eigenvalue of one at $b=1/2$ gives no interacting nonexistence theorem. The easy-axis odd operator extends across this boundary without a singularity, and its spin-reversal character prevents a continuously normalized limit from turning into the even projector within a spin-flip symmetric family. Section~\ref{sec:readout} gives the consequence for measurements.

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Established boundary charges of \eqref{eq:xxzbond}, with $d=b\eta$ and zero field. The Ising row describes the rescaled limiting Hamiltonian.}\label{tab:xxzphases}
\begin{tabular}{@{}p{.25\linewidth}p{.29\linewidth}p{.39\linewidth}@{}}
\toprule
Bulk & $0\le b\le 1/2$ & $1/2<b<1$\\
\midrule
Free XX, $\Delta=0$ & None (mixing, proved) & Two bound orbitals, explicit even $P$\\
Easy plane, $0<\Delta<1$ & None constructed (open) & Even $P$\\
XXX, $\Delta=1$ & None constructed (open) & Even $P$; canonical XXX residue is a projector throughout\\
Easy axis, $1<\Delta<\infty$ & Odd $\Psi_d$ & Odd $\Psi_d$ and even $P$, at the same end\\
Strict Ising limit & \multicolumn{2}{l}{Every diagonal local observable is conserved.}\\
\bottomrule
\end{tabular}
\end{table}

For an interacting chain with both an impurity and a magnetic field, the direction and position of the field matter. A longitudinal field on spin~1 breaks $\mathcal F$. A transverse field along $x$ preserves $\mathcal F$, but changes the boundary matrix. Gehrmann and Essler established localized modes for transverse fields at an otherwise homogeneous XXZ end \cite{Gehrmann}. The XYZ impurity construction also permits boundary fields \cite[Sec.~3]{XYZimpurity}. The two-charge domain derived here uses the field-free impurity. Equation~\eqref{eq:freefieldcount} gives the field-dependent classification at the free endpoint. Appendix~\ref{sec:fieldmagnons} gives the exact field-dependent bound-level count in the interacting one-magnon sector. The corresponding many-body charge classification remains open.

\section{Which boundary excitation does the charge measure?}\label{sec:readout}

We first find a boundary excitation as a wave function and then ask what the conserved charge measures on it. A single down spin above the all-up state reduces the spin chain to an ordinary hopping problem. Section~\ref{sec:xxxonemagnon} solves this problem for one concrete XXX impurity. Section~\ref{sec:onemagnonreadout} then gives an XXZ example with two bound orbitals at the same end and shows that the two charges distinguish them. Only after these one-magnon calculations do we turn to the many-body occupation conjecture in Section~\ref{sec:bethetowers}.

\subsection{One bound magnon at an XXX impurity}\label{sec:xxxonemagnon}

Take the XXX Hamiltonian \eqref{eq:prosenH} at the worked coupling $g=16/7$ ($b=3/4$), chosen so that the spatial decay ratio is the simple fraction $r=-1/3$. We work on the half-line, or take the limit of a finite chain with its right end sent to infinity. Let $\ket{\Uparrow}$ be the all-up reference state. A basis state $\ket{j}$ has just one down spin, at site $j$, so the wave function and its normalization are
\begin{equation}
 \ket{j}=\ket{\uparrow\cdots\uparrow\downarrow_j\uparrow\cdots},
 \qquad \ket{f}=\sum_{j\ge1}f_j\ket{j},\qquad
 \sum_{j\ge1}|f_j|^2=1 .
 \label{eq:oneparticlebasis}
\end{equation}
We measure energies relative to $\ket{\Uparrow}$. In a finite chain this subtraction gives
\begin{equation}
 H_N^{\rm P}-E_{\Uparrow,N}\id
 =g(\id-P_{12})+\sum_{j=2}^{N-1}(\id-P_{j,j+1}),
 \qquad g=\frac{16}{7} .
 \label{eq:xxxmagnonH}
\end{equation}
Here $P_{j,j+1}$ exchanges the two spins. On a bond containing the down spin, $\id-P_{j,j+1}$ gives its original position minus the position reached by hopping across that bond. Acting on \eqref{eq:oneparticlebasis} therefore gives the half-line eigenvalue equations
\begin{align}
 \varepsilon f_1&=g(f_1-f_2),\nonumber\\
 \varepsilon f_2&=g(f_2-f_1)+(f_2-f_3),\nonumber\\
 \varepsilon f_j&=2f_j-f_{j-1}-f_{j+1},\qquad j\ge3 .
 \label{eq:xxxmagnonequations}
\end{align}
The first two equations match the impurity to the bulk. For a bound state we try a geometric tail,
\begin{equation}
 f_j=f_2r^{j-2}\quad(j\ge2),\qquad |r|<1,
 \qquad \varepsilon=2-r-r^{-1} .
 \label{eq:xxxmagnontail}
\end{equation}
The dispersion follows by substitution into the third line of \eqref{eq:xxxmagnonequations}. Eliminating $f_1$ from the first two lines and using this dispersion gives
\begin{equation}
 (r-1)\big[(g-1)r^2-2(g-1)r-1\big]=0 .
 \label{eq:xxxmagnonmatching}
\end{equation}
At $g=16/7$ the candidate roots are $1,-1/3,7/3$. Only $r=-1/3$ is normalizable. The first boundary equation then fixes the relative amplitude at the impurity:
\begin{equation}
 r=-\frac13,\qquad \varepsilon_{\rm B}=\frac{16}{3},
 \qquad f_2=-\frac43f_1 .
 \label{eq:xxxmagnonpoint}
\end{equation}
Thus the normalized bound state, written out in the spin basis, is
\begin{equation}
 \ket{B}=\frac1{\sqrt3}\left(
 \ket1-\frac43\ket2+\frac49\ket3-\frac4{27}\ket4+\cdots\right).
 \label{eq:xxxboundexplicit}
\end{equation}
Its normalization is the geometric sum
\begin{equation}
 \langle B|B\rangle
 =\frac13\left[1+\frac{16}{9}\sum_{m=0}^{\infty}\frac1{9^m}\right]=1 .
 \label{eq:xxxboundnorm}
\end{equation}
Beyond site~2 the amplitude alternates in sign and decreases by a factor of three at each step. An extended bulk wave has $r=e^{\ii k}$ and energy $\varepsilon(k)=2-2\cos k\in[0,4]$. The bound level $16/3$ therefore lies above this band in the sign convention of \eqref{eq:prosenH}.

The same calculation also gives the localization threshold. Write $g=(1-b^2)^{-1}$, with $0<b<1$. The decaying candidate and its normalized wave function are
\begin{align}
 r_{\rm B}&=\frac{b-1}{b},&
 \varepsilon_{\rm B}&=\frac1{b(1-b)},\nonumber\\
 \ket{B_b}&=\sqrt{\frac{2b-1}{2b}}
 \left[\ket1-\frac1b\sum_{j=2}^{\infty}
 \left(\frac{b-1}{b}\right)^{j-2}\ket j\right],
 &&\frac12<b<1 .
 \label{eq:xxxboundgeneral}
\end{align}
The condition $|r_{\rm B}|<1$ is exactly $b>1/2$, or $g>4/3$. At equality the tail has constant modulus and is not square summable. As $b\to1$, the state approaches $(\ket1-\ket2)/\sqrt2$: a singlet on the first bond with all remaining spins up.

We can now test the singlet-range projector $P_N$ of \eqref{eq:xxzrange}, using its rational XXX limit. At $z=b-1$, divide each gate $\check R(z)$ by its value $b$ on two up spins. Its block on the two one-down-spin configurations is
\begin{equation}
 \frac1b\check R(b-1)\big|_{\text{one down spin}}
 =\begin{pmatrix}b^{-1}&r_{\rm B}\\r_{\rm B}&b^{-1}\end{pmatrix} .
 \label{eq:xxxsingletgate}
\end{equation}
Applying these gates successively to $\ket1-\ket2$ gives the coefficients in \eqref{eq:xxxboundgeneral}, apart from a last-site discrepancy of order $|r_{\rm B}|^{N-2}$. The normalized vectors therefore converge in one-particle norm. The limiting range projector and its two possible answers are
\begin{equation}
 P^{(1)}=\ket{B_b}\bra{B_b},\qquad
 P^{(1)}\ket{B_b}=\ket{B_b},\qquad
 P^{(1)}\ket{f_{\rm sc}}=0,
 \label{eq:xxxonecharge}
\end{equation}
where $\ket{f_{\rm sc}}$ is any scattering wave packet. This calculation directly identifies the one-magnon limit of the singlet-range construction; it does not infer that limit from convergence in the infinite-temperature trace. The canonical derivative projector $\id-X_H$ is a separate construction. Proposition~\ref{prop:xxzresidues} identifies the two in a strong-coupling subregion. Its many-body occupation interpretation on the full interval $g>4/3$ will be stated in Conjecture~\ref{conj:xxxoccupation}.

\subsection{Two bound orbitals at the same XXZ boundary}\label{sec:onemagnonreadout}

The ordinary boundary root and the impurity bound root of this easy-axis chain are already known from the Bethe-ansatz analysis of Kattel and collaborators \cite{KattelXXZ}. Here we ask which orbital each conserved boundary charge measures. We first exhibit both wave functions at one coupling and compare their measured charges, then derive the general formulas and identify their Bethe roots in \eqref{eq:xxzboundaryroots} below. Use the basis \eqref{eq:oneparticlebasis} for the antiferromagnetic Hamiltonian \eqref{eq:xxzbond} (whose overall sign is opposite to $H_N^{\rm P}$ in Section~\ref{sec:xxxonemagnon}), and set
\begin{equation}
 \Delta=2,\qquad
 s=\frac{J_\perp}{J}=\frac{9\sqrt{33}}{17},\qquad
 t=\frac{J_z^{\rm e}}J=\frac{66}{17} .
 \label{eq:xxzmagnonpoint}
\end{equation}
These couplings lie on the integrable antiferromagnetic branch with $\cosh\eta=2$ and $\cosh d=9/\sqrt{33}$ ($\eta/2<d<\eta$, $b\approx 0.774$), chosen so that the two decay factors are the simple fractions $\xi_{\rm o}=1/2$ and $\xi_{\rm e}=-1/4$. Both charges constructed in Section~\ref{sec:xxzimp} are therefore localized.

For this Hamiltonian it is convenient to subtract the all-up energy $E_\Uparrow$, divide by $2J$, and add $2\Delta$. Denote the resulting one-magnon energy by $E$:
\begin{equation}
 E=\frac{E_{\rm phys}-E_\Uparrow}{2J}+2\Delta,
 \qquad v_1=2\Delta-t,\qquad v_2=\Delta-t .
 \label{eq:xxzmagnonunits}
\end{equation}
The bulk hopping now has positive sign, and the eigenvalue equations are
\begin{align}
 Ef_1&=v_1f_1+sf_2,\nonumber\\
 Ef_2&=sf_1+v_2f_2+f_3,\nonumber\\
 Ef_j&=f_{j-1}+f_{j+1},\qquad j\ge3 .
 \label{eq:xxzmagnonequations}
\end{align}
Thus the scattering band is $[-2,2]$, and the zero of $E$ is its centre. At \eqref{eq:xxzmagnonpoint}, the first two on-site potentials are $v_1=2/17$ and $v_2=-32/17$. Inserting $f_j=f_2\xi^{j-2}$ into the bulk equation gives $E=\xi+\xi^{-1}$. Matching the first two sites then gives two decaying solutions,
\begin{equation}
 \xi_{\rm o}=\frac12,\quad E_{\rm o}=\frac52,
 \quad \frac{(f_{\rm o})_2}{(f_{\rm o})_1}=\frac9{2\sqrt{33}},
 \qquad
 \xi_{\rm e}=-\frac14,\quad E_{\rm e}=-\frac{17}{4},
 \quad \frac{(f_{\rm e})_2}{(f_{\rm e})_1}=-\frac{\sqrt{33}}4 .
 \label{eq:xxztwolevels}
\end{equation}
The corresponding normalized states are
\begin{align}
 \ket{f_{\rm o}}&=\frac1{4\sqrt{15}}
 \left(2\sqrt{33}\ket1+9\ket2+\frac92\ket3+\frac94\ket4+\cdots\right),\nonumber\\
 \ket{f_{\rm e}}&=\frac{\sqrt5}{16}
 \left(4\ket1-\sqrt{33}\ket2+\frac{\sqrt{33}}4\ket3
 -\frac{\sqrt{33}}{16}\ket4+\cdots\right).
 \label{eq:xxzboundexplicit}
\end{align}
Beyond site~2 the amplitudes decrease in magnitude by factors of two and four, respectively. The first has no sign alternation and lies above the band; the second alternates and lies below it. Their energies have unequal magnitudes. The geometric tails give unit norm, and their overlap vanishes:
\begin{equation}
 \langle f_{\rm o}|f_{\rm e}\rangle
 =\frac1{64\sqrt3}\left[8\sqrt{33}
 -9\sqrt{33}\sum_{m=0}^{\infty}\left(-\frac18\right)^m\right]=0 .
 \label{eq:xxzboundoverlap}
\end{equation}
We use the labels $\mathrm{o}$ and $\mathrm{e}$ for the orbital detected by the odd charge $\Psi_d$ and the even projector $P$, respectively. They do not denote spin-reversal parities of the states: reversing all spins also reverses the reference vacuum. The charge measurements, whose restrictions we derive below in \eqref{eq:oddmagnon} and \eqref{eq:evenmagnon}, are
\begin{equation}
 \begin{array}{c|ccc}
     &f_{\rm o}&f_{\rm e}&\text{scattering subspace}\\ \hline
   \Psi_d^{(1)}&-1&+1&+1\\
   P^{(1)}&0&1&0
 \end{array}
 \label{eq:orbitalsreadout}
\end{equation}
The negative Fendley sign detects the upper orbital, whereas the even projector detects the lower impurity orbital (Fig.~\ref{fig:xxzorbitals}). The two measurements therefore answer different questions even though both orbitals are localized at the left end.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{0.38\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[
  width=5.3cm, height=5.8cm,
  xmin=-0.8, xmax=0.8, ymin=-5.1, ymax=3.85,
  xtick=\empty,
  ytick={-4.25, -2, 0, 2},
  yticklabels={$-\tfrac{17}{4}$, $-2$, $0$, $2$},
  ylabel={One-magnon energy $E$},
  axis lines=left,
  tick label style={font=\footnotesize},
  label style={font=\small},
  title style={font=\bfseries\small},
  title={(a) Spectrum ($\Delta=2$)},
  clip=false
]
\addplot[draw=none, fill=figslate!18] coordinates {(-0.55,-2) (0.55,-2) (0.55,2) (-0.55,2)} -- cycle;
\addplot[figslate!80, line width=0.6pt] coordinates {(-0.55,-2) (0.55,-2)};
\addplot[figslate!80, line width=0.6pt] coordinates {(-0.55,2) (0.55,2)};
\node[font=\scriptsize, figslate!90!black, align=center] at (axis cs:0, 0) {Scattering band\\[-1pt]$[-2,2]$\\[-1pt]\tiny$(\Psi_d^{(1)},P^{(1)})=(+1,0)$};

\addplot[figblue, line width=1.8pt] coordinates {(-0.52, 2.5) (0.52, 2.5)};
\node[font=\scriptsize, figblue!90!black, anchor=south] at (axis cs:0, 2.65) {$\ket{f_{\rm o}}$ ($E_{\rm o}=\tfrac52$): $(-1,0)$};

\addplot[figred, line width=1.8pt] coordinates {(-0.52, -4.25) (0.52, -4.25)};
\node[font=\scriptsize, figred!90!black, anchor=south] at (axis cs:0, -4.08) {$\ket{f_{\rm e}}$: $(+1,1)$};
\end{axis}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.59\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[
  width=8.5cm, height=5.8cm,
  xmin=0.5, xmax=8.5, ymin=-0.95, ymax=0.92,
  xlabel={Site index $j$},
  ylabel={Amplitude $f_j$},
  xtick={1,2,3,4,5,6,7,8},
  ytick={-0.8, -0.4, 0, 0.4, 0.8},
  axis lines=box,
  grid=major,
  grid style={figslate!18},
  tick label style={font=\footnotesize},
  label style={font=\small},
  legend style={font=\scriptsize, at={(0.97,0.96)}, anchor=north east, fill=white, draw=figslate!40},
  title style={font=\bfseries\small},
  title={(b) Bound-orbital wave functions}
]
\addplot[figslate!60, line width=0.6pt, forget plot] coordinates {(0.5,0) (8.5,0)};

\addplot[figblue, line width=1.0pt, mark=*, mark size=2.1pt] coordinates {
  (1, 0.74162) (2, 0.58095) (3, 0.29047) (4, 0.14524)
  (5, 0.07262) (6, 0.03631) (7, 0.01815) (8, 0.00908)
};
\addlegendentry{$f_{\rm o}$ ($\xi_{\rm o}=\tfrac12$, odd charge)}

\addplot[figred, line width=1.0pt, dashed, mark=square*, mark size=2.0pt, mark options={solid}] coordinates {
  (1, 0.55902) (2, -0.80283) (3, 0.20071) (4, -0.05018)
  (5, 0.01254) (6, -0.00314) (7, 0.00078) (8, -0.00020)
};
\addlegendentry{$f_{\rm e}$ ($\xi_{\rm e}=-\tfrac14$, even projector)}
\end{axis}
\end{tikzpicture}
\end{minipage}
\caption{One-magnon spectrum and coexisting bound orbitals at the easy-axis XXZ coexistence point \eqref{eq:xxzmagnonpoint} ($\Delta=2$, $J_\perp/J=9\sqrt{33}/17$, $J_z^{\rm e}/J=66/17$). (a)~The scattering band $[-2,2]$ lies between the upper boundary orbital $\ket{f_{\rm o}}$ ($E_{\rm o}=5/2$, detected by $\Psi_d^{(1)}=-1$) and the lower impurity orbital $\ket{f_{\rm e}}$ ($E_{\rm e}=-17/4$, detected by $P^{(1)}=1$). (b)~Spatial amplitudes \eqref{eq:xxzboundexplicit} showing monotone decay for $f_{\rm o}$ versus sign-alternating decay for $f_{\rm e}$.}\label{fig:xxzorbitals}
\end{figure}

To obtain the general dependence on anisotropy and end exchange, keep $s,t,v_1,v_2$ arbitrary in \eqref{eq:xxzmagnonequations}. Eliminating $f_1$ gives the matching condition
\begin{equation}
 (\xi^{-1}-v_2)(\xi+\xi^{-1}-v_1)=s^2,\qquad |\xi|<1 .
 \label{eq:singlematching}
\end{equation}
Substitution from \eqref{eq:xxzbond} factorizes the cubic obtained after multiplication by $\xi^2$. For $d\ne0$ its three candidate decay factors are
\begin{equation}
 \xi_{\rm o}=\Delta^{-1},\qquad
 \xi_-=\frac{\sinh(d-\eta)}{\sinh d},\qquad
 \xi_+=\frac{\sinh(d+\eta)}{\sinh d}.
 \label{eq:magnonratios}
\end{equation}
Limits at $\Delta=0$ or $\eta=0$ use the corresponding sine or rational weights and retain only finite roots. In the massive antiferromagnetic chain $\xi_{\rm o}<1$ already for the free boundary. The negative root $\xi_{\rm e}:=\xi_-$ becomes normalizable precisely at $b>1/2$, while $\xi_+>1$ throughout. The two bound levels are on opposite sides of the one-magnon band. Their energies need not be opposite: $E_{\rm o}=\Delta+\Delta^{-1}$ is independent of $d$, whereas $E_{\rm e}=\xi_-+\xi_-^{-1}$ varies with the end exchange.

To identify the two orbitals with the known Bethe solutions, take $\eta>0$ and $\eta/2<d<\eta$. In the rapidity convention of Ref.~\cite{KattelXXZ}, the bulk plane-wave factor is
\begin{equation}
 \xi(\lambda)=\frac{\sin[(\lambda-\ii\eta)/2]}
                         {\sin[(\lambda+\ii\eta)/2]} .
 \label{eq:xxzbethefactor}
\end{equation}
Substitution identifies the half-chain roots and their decaying factors:
\begin{align}
 \lambda_{\rm o}&=\pi+\ii\eta,&
 \xi(\lambda_{\rm o})&=\Delta^{-1}=\xi_{\rm o},\nonumber\\
 \lambda_{\rm e}&=\ii(2d-\eta),&
 \xi(\lambda_{\rm e})&=\frac{\sinh(d-\eta)}{\sinh d}=\xi_- .
 \label{eq:xxzboundaryroots}
\end{align}
Each orbital contains one Bethe root and belongs to the same one-magnon sector. The displayed representatives select $|\xi|<1$; replacing $\lambda$ by $-\lambda$ gives the reciprocal factor in the open-chain Bethe wave. These root values refer to the half-chain limit. In the hyperbolic variable $u=-\ii\lambda/2-\eta/2$, for which $\xi=\sinh u/\sinh(u+\eta)$, they are $u_{\rm o}=\ii\pi/2$ modulo $\ii\pi$ and $u_{\rm e}=d-\eta$. Thus they coincide with the half-period and singlet rapidity used in Sections~\ref{sec:xxzodd} and~\ref{sec:xxzeven}.

These are the previously known roots $\lambda_{\rm bs}=\pi\pm\ii\eta$ and $\lambda_d=\pm\ii(\eta-2d)$ of Kattel and collaborators \cite[arXiv v2, Sec.~IV~A~3, Eqs.~(20)--(22)]{KattelXXZ}. Their analysis distinguishes the ordinary boundary mode from the impurity bound mode in the same coexistence interval. On the antiferromagnetic Bethe sea, the ordinary root has zero dressed energy and the impurity root has the dressed energy in their Eq.~(21). Those energies include the response of the real-root sea; our one-magnon energies \eqref{eq:xxzmagnonunits} use the polarized reference state. The existence of the two root types is therefore an established result. Our calculation identifies which of these known orbitals is detected by $\Psi_d$ and by $P$; the many-body occupation question will be discussed in Section~\ref{sec:bethetowers}.

We now derive the charge measurements in \eqref{eq:orbitalsreadout}. Put $x=\Delta^{-1}$, $D=\cosh d$ and $K=1+x^2(D^2-1)$. In the one-magnon space the normalized odd charge and its negative-sign orbital are
\begin{align}
 \Psi_d^{(1)}&=\id-2\ket{f_{\rm o}}\bra{f_{\rm o}},&
 (f_{\rm o})_1&=\sqrt{(1-x^2)/K},&
 (f_{\rm o})_j&=(f_{\rm o})_1D x^{j-1}\quad (j\ge2).
 \label{eq:oddmagnon}
\end{align}
To see this directly, restrict the Pauli expansion \eqref{eq:xyzlimexpansion} of Appendix~\ref{app:xxxlimit} to one down spin. Terms with two or more disjoint transverse pairs annihilate this sector. At $d=0$ the empty product gives the diagonal elements $1-2(1-x^2)x^{2(j-1)}$. One transverse pair at $j<k$ contributes $-2(1-x^2)x^{j+k-2}$ after summing the final $\sigma^z$ over sites beyond $k$. The first-site coefficients of \eqref{eq:xxzodd} then give exactly \eqref{eq:oddmagnon}. Its wave function obeys \eqref{eq:singlematching} at $\xi_{\rm o}$.

In the same space the initial singlet range in \eqref{eq:xxzrange} is the line spanned by $\ket1-\ket2$. Divide each gate by its amplitude $\sinh d$ on two up spins. Its one-magnon block has diagonal entries $\sinh\eta/\sinh d$ and off-diagonal entries $\xi_-$. Propagating the line towards the right therefore gives
\begin{equation}
 P^{(1)}=\ket{f_{\rm e}}\bra{f_{\rm e}},\qquad
 (f_{\rm e})_j=-(f_{\rm e})_1
      \frac{\sinh\eta}{\sinh d}\,\xi_-^{j-2}\quad(j\ge2).
 \label{eq:evenmagnon}
\end{equation}
The normalization is explicit:
\begin{equation}
 (f_{\rm e})_1=\left[1+
 \frac{\sinh^2\eta}{\sinh^2d\,(1-\xi_-^2)}\right]^{-1/2} .
 \label{eq:evenmagnonnorm}
\end{equation}
The last-site discrepancy in the finite vector is $O(|\xi_-|^{N-2})$. Thus \eqref{eq:evenmagnon} is the limit of the actual one-magnon range projectors whenever $|\xi_-|<1$. This vacuum-sector limit is obtained directly, independently of tracial convergence. The identity $\Delta-\xi_-=(\sinh\eta)\coth d$ makes the geometric sum for $\langle f_{\rm o}|f_{\rm e}\rangle$ vanish. These restrictions prove every entry of \eqref{eq:orbitalsreadout} throughout the massive coexistence region.

Equation~\eqref{eq:magnonratios} also clarifies the scope of the mode count in Table~\ref{tab:xxzphases}. For $0<\Delta<1$, $\xi_{\rm o}>1$ and $\xi_-$ is normalizable for $\beta>\gamma/2$. The third root $\sin(\beta+\gamma)/\sin\beta$ gives an additional one-magnon bound level if $\beta>(\pi-\gamma)/2$, possible on this branch for $\gamma>\pi/3$. A one-magnon level in this strip does not by itself supply a many-body odd involution. At the free point the two normalizable roots reduce to the orbitals in \eqref{eq:freePsinglet}.

\subsection{Spin reversal and the two measurements}\label{sec:parityreadout}

The different answers in \eqref{eq:orbitalsreadout} have a symmetry counterpart. Let $\mathcal F$ reverse every spin, as in Section~\ref{sec:xxzH}. This is an internal symmetry and acts without exchanging the two ends of the chain. For the field-free easy-axis impurity in the coexistence region, define $S_\pm=(\id\pm\Psi_d)/2$. The two transformation laws give
\begin{equation}
 \mathcal F(S_+)=S_-,\quad \mathcal F(S_-)=S_+,\qquad
 \mathcal F(P)=P,\quad \mathcal F(\id-P)=\id-P .
 \label{eq:spinflipreadout}
\end{equation}
The minus sign in $\mathcal F(\Psi_d)=-\Psi_d$ belongs to the operator. Its measured eigenvalue can be either sign. In a basis of symmetry eigenstates an odd operator has zero diagonal expectation and takes a state into the opposite parity sector. In a basis diagonalizing the conserved $\Psi_d$, reversing every spin exchanges the $+1$ and $-1$ states. This is the parity pairing when the energy levels are exactly degenerate, or asymptotically paired for a long chain with two free ends. The tracial $L^2$ bounds established here do not by themselves imply exponentially accurate pairing uniformly over all finite-chain eigenstates. For the even projector $P$, reversing the spins preserves its answer.

One can ask a more quantitative question without assuming that $P$ and $\Psi_d$ commute. Prepare the infinite-temperature ensemble restricted to the range of $P$ and measure the sign of $\Psi_d$. Invariance of the trace and \eqref{eq:spinflipreadout} give
\begin{equation}
 \omega(P S_+)=\omega(P S_-)=\tfrac18,\qquad
 \omega((\id-P) S_+)=\omega((\id-P) S_-)=\tfrac38 .
 \label{eq:twomeasures}
\end{equation}
Indeed the two terms in the first pair add to $\omega(P)=1/4$, and similarly for its complement. By cyclicity, $\omega(P S_\pm P)=\omega(P S_\pm)$. In either prepared sector the conditional probability of each sign is exactly $1/2$. In particular $\omega((P-\id/4)\Psi_d)=0$. Thus these two binary measurements cannot label the same occupied sector, even up to an exchange of labels. This argument yields sequential measurement probabilities; interpreting them as dimensions of joint eigenspaces would also require $[P,\Psi_d]=0$.

For a finite-chain check, we took $\Psi_{d,N}=\mathbb E_N\Psi_d$ by retaining only terms supported on sites $1,\ldots,N$ in \eqref{eq:xyzlimexpansion} (Appendix~\ref{app:xxxlimit}) before normalizing the homogeneous mode and applying \eqref{eq:xxzodd}. We constructed $P_N$ by orthonormalizing a basis of the transported singlet range in \eqref{eq:xxzrange}. At $\eta=1$ and $d=3/4$ we obtained $\|[P_N,\Psi_{d,N}]\|_2=1.07\times10^{-2},\,2.91\times10^{-3},\,1.29\times10^{-3}$ for $N=4,5,6$, respectively. These values are consistent with asymptotic commutation in the half-chain limit. An analytic proof remains open.

\subsection{Many-body occupation and the XXX conjecture}\label{sec:bethetowers}

The preceding wave functions identify what the charges detect on a single magnon. With several magnons present, scattering can change the wave function near the impurity. A many-body occupation interpretation must therefore identify an entire family of eigenstates independently of the charge and then determine its action on that family. We return first to the XXX impurity of Section~\ref{sec:xxxonemagnon}.

The infinite-temperature trace gives a useful constraint on such an identification. A projector onto one finite-chain eigenstate has squared tracial norm $1/\dim\mathcal H_N$. A projector onto a tower occupying a fraction $p_N$ of the spectrum has centered squared norm $p_N(1-p_N)$. A nontrivial tracial boundary projector must select a sector of nonvanishing trace fraction. States with a fixed number of magnons above the polarized vacuum occupy a vanishing fraction of the full spectrum, so the one-magnon result alone cannot establish this many-body assignment.

For the XXX impurity, Kattel and collaborators identified the towers distinguished by an elementary impurity root \cite{Kattel}. Zhakenov, Kattel and Andrei calculated their thermodynamics, including the fractions of states in the two towers \cite{ZhakenovTowers}. Zhakenov and collaborators also studied the corresponding boundary-bound-state phases in the spin-$s$ extension \cite{Zhakenov}. The two complementary residues of the fusion product give a spin-rotation invariant distinction even at zero field. In the following conjecture $X_H$ denotes the canonical projector from Theorem~\ref{thm:xxxprojector}.

Zhakenov, Kattel and Andrei identified the boundary-root tower at strong coupling by exact diagonalization and followed it to weaker coupling using eigenstate overlaps in each magnetization sector \cite[Supplemental Material, Figs.~5--7]{ZhakenovTowers}. Their fraction of states in this tower agrees with the normalized trace $\omega(\id-X_H)=1/4$.

\begin{conjecture}[Boundary-root occupation]\label{conj:xxxoccupation}
For the homogeneous-bulk Hamiltonian \eqref{eq:prosenH} at $g>4/3$, $\id-X_H$ projects onto the thermodynamic Bethe tower containing the elementary boundary root, and $X_H$ projects onto the tower without it.
\end{conjecture}

We tested the conjecture by exact diagonalization at $b=3/4$ ($g=16/7$). For each spin multiplet we reconstructed the Baxter polynomial from transfer-matrix eigenvalues using the single-impurity form of the $TQ$ relation \cite[Appendix~A, Eqs.~(A8)--(A9)]{Kattel}. We formed the projector $P_{{\rm B},N}$ onto the multiplets with a zero within $1/8$ of $z=b-1=-1/4$. For $N=8,10,12$ spins, this criterion selected one quarter of the states at each size. The normalized Hilbert--Schmidt distances $\|P_{{\rm B},N}-(\id-X_N)\|_2$ (with $X_N$ from \eqref{eq:residue}) were $8.90\times10^{-6}$, $2.63\times10^{-7}$ and $7.44\times10^{-9}$, respectively.

For the odd XXZ charge, a related many-body occupation rule has been studied. Essler, Fendley and Vernier considered spin-$1/2$ easy-axis XXZ without an impurity bond, with a free left end and a nonzero diagonal field at the right end subject to their Eq.~(124) \cite[Sec.~5]{Essler}. Fixing this end and a Bethe reference state gives an oriented occupation label. Their Eq.~(127) gives the exact finite-chain charge eigenvalue in terms of \emph{all} Bethe roots. In their sign convention the limiting eigenvalue is $+1$ without a string associated with the left boundary parameter $\widetilde\xi^-=\ii\pi/2$, and $-1$ with such a string, in the classes they establish analytically. The calculation treats $E-E_{\rm GS}=O(1)$, a fixed number of complex roots on a sea of real roots, and elementary boundary roots. They conjecture the same sign rule for the whole spectrum, including longer boundary strings, and support it with finite-size Bethe data \cite[Eqs.~(128)--(129) and App.~D]{Essler}. The right field is reversed by flipping all spins. A Bethe state prepared with that end condition and a spin-parity eigenstate of a chain with two free ends are different preparations. Equation~\eqref{eq:spinflipreadout} explains why a signed readout in the former is consistent with a vanishing odd expectation in the latter.

\section{Discussion}\label{sec:end}

The open-chain fusion identity yields two distinct boundary charges: the half-period derivative gives an odd involution, while the partial derivative at the XXX fusion zero gives an even projector. While these transfer-matrix constructions establish conservation, localization, and infinite-temperature sector weights, determining which physical boundary excitations each charge measures requires evaluating them on eigenstates. This distinction is sharpest in the easy-axis XXZ coexistence regime, where both charges act at the same modified end and the one-magnon sector already supports two orthogonal bound states: the ordinary boundary magnon has a monotone decaying tail and gives $\Psi_d^{(1)}=-1$, $P^{(1)}=0$, whereas the impurity magnon has a sign-alternating tail and gives $\Psi_d^{(1)}=+1$, $P^{(1)}=1$.

Several questions remain open for the spin-$1/2$ impurity models studied here. Theorem~\ref{thm:xxzeven} establishes localization of the singlet-range projector $P$ throughout $1/2<b<1$ and $0\le\Delta<\infty$. For $0<\Delta<\infty$, Proposition~\ref{prop:xxzresidues} identifies $P$ with the complementary free-ended partial derivative near $b=1$. At the XXX point, Theorem~\ref{thm:xxxprojector} proves that the canonical residue $X_H$ is an orthogonal projector throughout $1/2<b<1$. Extending the identification of the two constructions beyond the strong-coupling interval, including $P=\id-X_H$ at XXX, remains open in the analysis presented here.

In the easy-axis coexistence regime it would be desirable to prove asymptotic commutation $[P,\Psi_d]=0$ analytically, and more generally to prove the many-body Bethe-tower occupation assignment for both XXX (Conjecture~\ref{conj:xxxoccupation}) and interacting XXZ. The classification of many-body boundary charges in the presence of boundary magnetic fields also remains open beyond the free-fermion and one-magnon bound-state counts obtained in Section~\ref{sec:xxzfree} and Appendix~\ref{sec:fieldmagnons}.

A promising further direction is the extension of these transfer-matrix constructions to higher-rank integrable spin chains. In the $\mathrm{SU}(n)$ permutation chain ($n\ge3$), a tuned diagonal field on site~1 or a projected boundary impurity of Frahm--Slavnov type \cite{FS} can realize a fundamental zero of the transfer matrix at a bulk-fixed rapidity. Preliminary calculations indicate that a single derivative at this zero produces conserved boundary projectors with unequal rational trace fractions via a simple unitary auxiliary contraction, without invoking a fusion identity, and that the resulting infinite-temperature projectors can behave quite differently in polarized few-particle sectors. Developing this higher-rank framework and exploring higher-spin or elliptic (XYZ) generalizations are natural directions for future work.

\section*{Acknowledgments}
We thank Toma\v{z} Prosen for valuable discussions. This work was supported by the National Research, Development and Innovation Office (NKFIH), Hungary, under grants K-145904 and 2026-4.1.1-MISSZI\'OK-2026-00005.

\appendix
\section{The XXZ half-period normalization}\label{app:halfperiod}

We relate the reflected product in \eqref{eq:halfcompare} to the first fusion identity \eqref{eq:fusionframework} and record the normalization of the resulting charge. In the conventions of Vernier, Yeh, Piroli and Mitra \cite{Vernier}, set the bulk staggering to zero, take $\eta>0$, and use the numerical matrices
\begin{align}
 K(u,\zeta)&=\operatorname{diag}\big(\sinh(\zeta+u),\sinh(\zeta-u)\big),\nonumber\\
 K^\pm(u)&=K(u+\eta/2\pm\eta/2,\zeta_\pm),&
 \zeta_+&=\ii\pi/2,\qquad \zeta_-=\pm\eta .                  \label{eq:xxzoldk}
\end{align}
The subscripts here follow their orientation of the chain: the end adjacent to $K^+$ is free and the far end adjacent to $K^-$ carries a tuned diagonal field. In the homogeneous normalization of Ref.~\cite{Vernier}, differentiating their double row $T_N(u)$ gives the exactly conserved finite-chain operator
\begin{equation}
 \Psi=\frac{\ii}{2\sinh^2\eta}\,T_N'(\ii\pi/2),            \label{eq:vypm}
\end{equation}
whose Pauli expansion localizes at the free end with unit coefficient on the boundary $\sigma^z$ spin and becomes odd under spin flip on the half-chain.

For the boundaries in \eqref{eq:xxzoldk}, the zero can be seen before differentiating. In the symmetric six-vertex normalization of Section~\ref{sec:xxzimp}, $K(u_*,\pm\eta)\propto\sigma_a^z$ at $u_*=\ii\pi/2$. Each pair of bulk $R$ matrices at the half-period takes $\sigma_a^z$ to a scalar times itself. The closing $K^+(u_*)$ is scalar, so the trace gives $T_N(u_*)=0$ at every length. This pull-through identity determines where to take the derivative. In other conventions the surviving auxiliary matrix is the identity and the closing trace vanishes. Gehrmann gives such cancellation criteria more generally \cite{GehrmannGeneric}.

To track the scalar factors, let $t_N(u)$ use the unnormalized six-vertex matrix of Section~\ref{sec:xxzH}, with the boundary matrices \eqref{eq:xxzoldk} and their orientation. The convention of Ref.~\cite{Vernier} divides each $R$ matrix by $\sinh(u+\eta)$. With zero site rapidities this gives
\begin{equation}
 T_N(u)=\frac{t_N(u)}{\sinh^{2N}(u+\eta)},\qquad
 \zeta(u)=-\sinh(u+\eta)\sinh(u-\eta).
 \label{eq:xxzfusionnormalization}
\end{equation}
The unnormalized transfer matrix obeys $t_N(-u-\eta)=t_N(u)$ and $t_N(u+\ii\pi)=t_N(u)$ \cite{NepomechieFusion}. Substituting $u=u_*+s$ and using these identities in the second factor gives the exact finite-chain relation
\begin{equation}
 T_N(u_*+s)T_N(u_*-s)
 =\frac{t_N(u)t_N(u-\eta)}{\zeta(u)^{2N}}
 =\frac{\delta_N(u)\id+t_N^{[1]}(u-\eta/2)}{\zeta(u)^{2N}}.
 \label{eq:xxzfusionconversion}
\end{equation}
Thus the normalized spin-one term in \eqref{eq:halfcompare} is
\begin{equation}
 \widetilde t_N^{[1]}(s)
 =\frac{t_N^{[1]}(u_*+s-\eta/2)}{\zeta(u_*+s)^{2N}}.
 \label{eq:xxzfusedremainder}
\end{equation}

For these boundaries the scalar singlet contraction is \cite[Eq.~(3.2)]{NepomechieFusion}
\begin{equation}
 \frac{\delta_N(u)}{\zeta(u)^{2N}}
 =\frac{\sinh(u+\eta)\sinh(u-\eta)\cosh^2u\,
          \sinh(2u-2\eta)\sinh(2u+2\eta)}
        {\sinh(2u-\eta)\sinh(2u+\eta)}.
 \label{eq:xxzsingletscalar}
\end{equation}
Substitution of $u=u_*+s$ yields the scalar used by Vernier and collaborators \cite[Supplemental Material, Eq.~(SC.38)]{Vernier},
\begin{equation}
 \kappa(s)=\frac{[\cosh(4\eta)-\cosh(4s)]\sinh^2s}
                   {2\sinh(\eta+2s)\sinh(\eta-2s)}
                   \cosh(\eta+s)\cosh(\eta-s)
          =4\cosh^4\eta\,s^2+O(s^4).
 \label{eq:xxzkappafusion}
\end{equation}
The scalar factors therefore match exactly. The finite-size remainder in \eqref{eq:halfcompare} is the normalized spin-one transfer matrix \eqref{eq:xxzfusedremainder}, with no additional scalar correction.

The estimate in Ref.~\cite[Supplemental Material, App.~C]{Vernier} makes this remainder and the needed Taylor coefficient vanish in normalized Hilbert--Schmidt norm as the far end recedes. Comparing the coefficient of $s^2$ in \eqref{eq:halfcompare} gives $-T_N'(u_*)^2\to4\cosh^4\eta\,\id$. Hence the unnormalized charge \eqref{eq:vypm} obeys $\Psi^2\to\coth^4\eta\,\id$ (matching Fendley's norm \eqref{eq:xyzlimnorm} at $X=Y=\Delta^{-1}$), while rescaling by $\tanh^2\eta=1-\Delta^{-2}$ yields the unit-square involution $\Psi_{\rm o}=\lim_{N\to\infty}\ii T_N'(u_*)/(2\cosh^2\eta)$ of \eqref{eq:oddmechanism}. The fusion identity identifies the operator whose decay is required; the estimate of that operator supplies the thermodynamic inversion relation. The fundamental half-period zero alone determines neither the square nor the localization length.

Gehrmann and Essler extended the transfer construction to the open XXZ Hamiltonian \cite{Gehrmann}
\begin{equation}
 H_{\rm XXZ}=\sum_{j=1}^{N-1}
 \big(\sigma^x_j\sigma^x_{j+1}+\sigma^y_j\sigma^y_{j+1}
                +\Delta\sigma^z_j\sigma^z_{j+1}\big)
 +\mathbf h_1\cdot\boldsymbol{\sigma}_1+\mathbf h_N\cdot\boldsymbol{\sigma}_N .
 \label{eq:oldXXZH}
\end{equation}
For $\Delta>1$ they allow a transverse field at the localized end ($h_1^z=0$) and a general integrable field at the opposite end. They obtain an exactly conserved operator at finite size and localization in the normalized Hilbert--Schmidt norm.

\section{Prosen's Hamiltonian MPO}\label{app:prosencomparison}
Let $Q_{\rm P}(\tau,\omega)$ be the MPO in Ref.~\cite[Eq.~(8)]{Prosen}, with bulk and boundary step parameters $\tau$ and $\omega$ (not to be confused with the product trace $\omega$ used elsewhere). Use Prosen's tensors $A^\nu$, left rows $a^\nu$, and closing vector $r_\ast=(\ket{13}+\ket{14}+\ket{15})/\sqrt3$. The bulk tensors in the Pauli coefficients are $A^\nu/\lambda_\ast$, where $A^0r_\ast=\lambda_\ast r_\ast$. We take $\omega=g\tau$ and define $Q_{\rm P}^{H}$ by
\begin{equation}
 \ip{\sigma_1^{\nu_1}\cdots\sigma_\ell^{\nu_\ell}}{Q_{\rm P}^{H}}
 =\lim_{\tau\downarrow0}\tau\,a^{\nu_1}
   \frac{A^{\nu_2}}{\lambda_\ast}\cdots
   \frac{A^{\nu_\ell}}{\lambda_\ast} r_\ast .
 \label{eq:prosenhamlimit}
\end{equation}
Here $\sigma^0=\id$. The factor $\tau$ fixes the normalization of the overall scale in Prosen's convention.

To take the limit, use a change of basis $T$ in Prosen's auxiliary space. Its first twelve columns are $\ket{1},\ldots,\ket{12}$ and its last four columns are
\[
 \ket{13}+\ket{14}+\ket{15},\quad
 \ket{13}-\ket{14},\quad
 \ket{13}+\ket{14}-2\ket{15},\quad \ket{16}.
\]
In these coordinates put
\[
 D_\tau=\operatorname{diag}(\tau^{-1},1)^{\oplus3}
     \oplus \tau^{-1}\id_6
     \oplus \operatorname{diag}(1,\tau^{-2},\tau^{-2},\tau^{-1}).
\]
Write
\begin{align}
 \mathsf A_H^\nu&=\lim_{\tau\downarrow0}
   D_\tau^{-1}T^{-1}(A^\nu/\lambda_\ast)TD_\tau,\nonumber\\
 \ell_H^\nu&=\lim_{\tau\downarrow0}\tau a^\nu TD_\tau,\qquad
 r_H=\sqrt3\,D_\tau^{-1}T^{-1}r_\ast.
 \label{eq:prosenhamtensors}
\end{align}
In the new coordinates $r_H=\ket{13}$. The factor $\sqrt3$ is included so that the coefficient in \eqref{eq:prosenhamlimit} is $\ell_H^{\nu_1}\mathsf A_H^{\nu_2}\cdots\mathsf A_H^{\nu_\ell}r_H/\sqrt3$.

The following sparse formulas give the limits in \eqref{eq:prosenhamtensors}. They follow by substituting $\omega=g\tau$ in Prosen's appendix, expanding the entries in the rescaled basis, and taking $\tau\downarrow0$. With $b=\sqrt{1-1/g}\in(1/2,1)$ and $z=b-1$ as in Section~\ref{sec:xxxresidue}, set $s=z^2$, $d=1+s$, $A_\ast=1-s$, $B_\ast=s-2z$, $x=1+2z$, $y=1-2z$, and $\lambda_H=A_\ast^2/(sd)$. Write $U^\nu=\lambda_H\mathsf A_H^\nu$. The matrix $U^0$ is diagonal. Its entries are $1$ at $1,3,5$, $\lambda_H$ at $13$, $(s+2)/d$ at $16$, and $-A_\ast/d$ at all remaining positions. For a column $v$, let $w=U^1v$. Its nonzero rows are
\begin{alignat*}{2}
 w_1&=\frac{6sd(1-3s)}{A_\ast B_\ast y}v_{13}
       +\frac{4sx}{3A_\ast B_\ast d}(v_{14}+v_{15})
       -\frac{2xy}{3d^2}v_{16},&
 \qquad w_2&=3v_{13},\\
 w_3&=-\frac{2sx}{A_\ast B_\ast}\left(\frac23v_7+v_8\right),&
 w_4&=-v_8/d,\\
 w_5&=-\frac{2sx}{A_\ast B_\ast}\left(\frac23v_{11}-v_{12}\right),&
 w_6&=v_{12}/d,\\
 w_7&=\frac{3B_\ast A_\ast^2}{4sxd^2}v_3,&
 w_8&=-\lambda_H v_4,\\
 w_{11}&=\frac{3B_\ast A_\ast^2}{4sxd^2}v_5,&
 w_{12}&=\lambda_H v_6,\\
 w_{14}&=-\frac{3B_\ast A_\ast^2}{4sxd}v_1,&
 w_{15}&=-\frac{B_\ast A_\ast^2}{4sxd}v_1,\\
 w_{16}&=v_1-\frac{6sd}{B_\ast y}v_2 .
\end{alignat*}
Let $\Pi$ permute the first twelve basis vectors by the cycles $(1\,5\,3)(2\,6\,4)(7\,11\,9)(8\,12\,10)$ (sending $\ket{1}\mapsto\ket{5}\mapsto\ket{3}\mapsto\ket{1}$, and similarly for the remaining cycles), fix $\ket{13}$ and $\ket{16}$, and act on $\ket{14},\ket{15}$ by the rotation induced by the cyclic permutation of Prosen's original positions $13,14,15$ in the difference coordinates of $T$:
\[
 \Pi\ket{14}=-\tfrac12\ket{14}-\tfrac12\ket{15},\qquad
 \Pi\ket{15}=\tfrac32\ket{14}-\tfrac12\ket{15}.
\]
Then
\begin{equation}
 U^\alpha=\Pi^{1-\alpha}U^1\Pi^{\alpha-1},\qquad
 \ell_H^0=(y/d)\bra{16},\qquad
 \ell_H^\alpha=\left(\bra1-\frac{2sd}{B_\ast}\bra2\right)\Pi^{\alpha-1},
 \qquad \alpha=1,2,3 .
 \label{eq:prosenhamends}
\end{equation}

\section{The XXX auxiliary-space calculation}\label{app:xxx}
We give the local tensors for the homogeneous XXX residue, its direct identification with Prosen's Hamiltonian MPO, and the contraction estimates for Theorems~\ref{thm:xxxhom}, \ref{thm:xxxprojector}, and~\ref{thm:triangle} (as well as Corollary~\ref{cor:triangleprojector}). In the homogeneous bulk take $\xi=0$, $z=b-1$, $s=z^2$, $x=2b-1$, $y=3-2b$, and $F=(1-z^2)^2$.

\subsection{MPO representation and differentiation}\label{app:xxxfolding}
Let $\sigma^0=\id$ and $\sigma^{1,2,3}$ be the Pauli matrices. For a physical Pauli index $\nu$, the fundamental double-row MPO tensor in auxiliary pair indices is
\begin{equation}
 L^\nu(u,\xi)_{ab,cd}=\tfrac12\Tr_p\!\left[
 \sigma^\nu(R(u-\xi))_{ca}(R(u+\xi))_{bd}\right].
\end{equation}
The entries of $R$ here are matrices on the physical site. At the impurity use the row with entries $\Tr_1(\sigma^\nu K_{ab}(u))/2$. With $e_0=\operatorname{vec}\id$ and $e_a=\operatorname{vec}((\sigma^a)^t)$ its bulk action is
\begin{align}
 L^0 e_0&=(u^2+u+1-\xi^2)e_0,&
 L^0 e_a&=(u^2+u-\xi^2)e_a,\nonumber\\
 L^a e_0&=(u+1)e_a,&
 L^a e_b&=u\delta_{ab}e_0-\ii\xi\sum_c\epsilon_{abc}e_c.     \label{eq:localfold}
\end{align}
Form the two-transfer tensor and the analogous product of boundary rows $k^\nu$ by Pauli multiplication. In the $e_\mu$ coordinates the one-transfer boundary rows for \eqref{eq:xxxk} are $2(u^2+u+1-b^2)e_0^\ast$ and $2u e_a^\ast$ for the identity and spin components, respectively, where $e_\mu^\ast$ is the coordinate covector. The bulk product tensor is
\begin{equation}
 M^\nu_\xi(u,v)=\sum_{\alpha,\beta=0}^3
 \tfrac12\Tr(\sigma^\nu\sigma^\alpha\sigma^\beta)
 L^\alpha(u,\xi)\otimes L^\beta(v,\xi).
\end{equation}
For the remainder of this appendix evaluate at $u=z=b-1$, $v=z-1$. A dot always differentiates only the first rapidity before this substitution. Write $e_{ab}=e_a\otimes e_b$, $p=1-z$, $S_0=\sum_a e_{aa}$, $B_a=e_{0a}$ and $C_a=\ii\sum_{cd}\epsilon_{acd}e_{cd}$. The four vectors
\begin{equation}
 \bar r=p e_{00}+zS_0,\qquad w_a=p e_{a0}+z(B_a+C_a)
\end{equation}
span an invariant $U_4$, killed at the boundary by every $k^\nu$. This follows by substituting \eqref{eq:localfold} and yields the scalar quotient used in \eqref{eq:killtwo}. In the derivative of a product exactly one factor is differentiated. Its upper triangular matrix of tensors and minimal physical quotient are
\begin{equation}
 \frac1F
 \begin{pmatrix}M^\nu&\dot M^\nu\\0&M^\nu\end{pmatrix},\qquad
 \mathcal V=(\C^{16}\oplus U_4)/(U_4\oplus0).
 \label{eq:auxquot}
\end{equation}
The denominator $F$ is held fixed when forming $\dot M$. Represent the upper quotient by $S_0,B_a,C_a$ and the five symmetric traceless tensors
\begin{equation}
 Q_1=e_{23}+e_{32},\quad Q_2=e_{31}+e_{13},\quad Q_3=e_{12}+e_{21},
 \quad Q_4=e_{11}-e_{22},\quad Q_5=e_{11}+e_{22}-2e_{33}.
\end{equation}
Use $\bar r,w_1,w_2,w_3$ for the lower copy. Setting $e_{00}\equiv-zS_0/p$ and $e_{a0}\equiv-z(B_a+C_a)/p$ in the upper copy defines the quotient projection. Write $\mathcal M^\nu_\xi$ for the induced matrix and $\iota$ for the representative inclusion. The closing column and the row representing the identity are $r_c=(b/xy)e_{\bar r}$ and $\lambda_I=(xy/b)e_{\bar r}^t$. Here $e_{\bar r}$ is the lower scalar coordinate unit vector. The centered impurity row is
\begin{equation}
 \ell_c^\nu=C_b^{-1}(k^\nu,\dot k^\nu)\iota
             -\tfrac34\delta_{\nu0}\lambda_I .
\end{equation}
Closure by $r_c$ gives the thermodynamic coefficients. To see the replacement of the finite right endpoint, the scalar identity channel has eigenvalues $F,\mu=s(s+2)$ and normalized leading projection $r=b\bar r/(xy)$ of $e_{00}$. The derivative of this projected endpoint lies in the invisible upper $U_4$. The decaying part is controlled below in Appendix~\ref{app:metric}.

\subsection{Direct comparison of the Hamiltonian MPOs}\label{app:prosenmatch}
Use the quotient basis of \eqref{eq:auxquot} in the order $S_0,B_a,C_a,Q_1,\ldots,Q_5,\bar r,w_a$. Let $G$ map it to the coordinates of \eqref{eq:prosenhamtensors}. Set $s=z^2$, $M=3s(1+s)$, $A_\ast=1-s$, $B_\ast=s-2z$, and define
\begin{align}
 \mathfrak a&=\frac{2xM^2}{3bA_\ast B_\ast},&
 \mathfrak p&=\frac{M}{A_\ast},&
 \mathfrak q&=-\frac{2zM}{bA_\ast},&
 \mathfrak r&=\frac{(2z^2-1)M}{bA_\ast},\nonumber\\
 \mathfrak u&=\frac{\ii M}{z},&
 \mathfrak v&=-\frac{2\ii M}{b},&
 \mathfrak w&=-\frac{2\ii zM}{b},&
 \mathfrak z&=\frac{3sM}{bz},\nonumber\\
 \mathfrak f&=-\frac{M^2}{bz},&
 \mathfrak c&=\frac{xy}{b},&
 \mathfrak g&=\frac{2zM^2(1+s)}{byA_\ast B_\ast}.
\end{align}
For $i_a=(1,3,5)_a$, $j_a=(2,4,6)_a$, and $k_a=(10,12,8)_a$, the singlet and vector images are
\begin{align}
 GS_0&=\mathfrak g\ket{16},&
 GB_a&=-\mathfrak a\ket{i_a}-\mathfrak p\ket{j_a}+\mathfrak u\ket{k_a},\nonumber\\
 GC_a&=-\mathfrak q\ket{j_a}+\mathfrak v\ket{k_a},&
 Gw_a&=\mathfrak a\ket{i_a}-\mathfrak r\ket{j_a}+\mathfrak w\ket{k_a},&
 G\bar r&=\mathfrak c\ket{13}.
\end{align}
The images of $Q_1,\ldots,Q_5$ are $\mathfrak z\ket9,\mathfrak z\ket{11},\mathfrak z\ket7,\mathfrak f\ket{14},\mathfrak f\ket{15}$, in that order. On each vector multiplicity space the determinant is $-4\ii x^2yM^4/(3b^3 A_\ast^2B_\ast)$. This and the nonzero singlet and quintet multipliers make $G$ invertible for $1/2<b<1$.

Substitution of the homogeneous tensors from \eqref{eq:localfold}--\eqref{eq:auxquot} and the limiting Prosen tensors from Appendix~\ref{app:prosencomparison} gives the one-site identities
\begin{equation}
 \mathsf A_H^\nu G=G\mathcal M^\nu_0,\qquad
 Gr_c=r_H,\qquad
 \ell_H^\nu G=\alpha_H\ell_c^\nu,\qquad \nu=0,1,2,3 .
 \label{eq:hamgaugerel}
\end{equation}
For the closing column, $Gr_c=\mathfrak c b/(xy)\ket{13}=\ket{13}$. For the tensor and row identities it suffices to substitute at $\nu=0,1$ and apply cyclic permutation for $\nu=2,3$. In the transfer basis the same permutation cycles the vector triplets and $Q_1,Q_2,Q_3$, and acts on $Q_4,Q_5$ by the rotation of the diagonal quintet. Contracting the one-site identities along an arbitrary Pauli word gives
\[
 \ell_H^{\nu_1}\mathsf A_H^{\nu_2}\cdots\mathsf A_H^{\nu_\ell}r_H
   =\alpha_H\ell_c^{\nu_1}\mathcal M_0^{\nu_2}\cdots
                  \mathcal M_0^{\nu_\ell}r_c .
\]
This proves \eqref{eq:prosenhamnorm} directly in the Hamiltonian limit.

\subsection{Minimality and convergence}\label{app:metric}
The four-site coefficient matrix across $(1,2)\,|\,(3,4)$ factors as $L_cR_c$. The rows of $L_c$ are $\ell_c^\mu\mathcal M_0^\nu$ and the columns of $R_c$ are $\mathcal M_0^\mu\mathcal M_0^\nu r_c$, indexed by $(\mu,\nu)\in\{0,1,2,3\}^2$. Covariance decomposes both factors into two singlets, three vector copies and one quintet.
To record a rank check, suppress nonzero numerical and monomial factors in $b,1-b,x,y$, and put
\begin{align*}
 A&=4b^2,& B&=4(b-2)^2,& C&=4z^2,\\
 q_1&=-4b^2+8b,& q_2&=-12b^2+24b-8,&
 q_3&=4b^2-12b+12,\\
 p_0&=-4b^2+4b+4 .
\end{align*}
Evaluating the two singlet and vector determinants and the quintet multiplier by \eqref{eq:localfold} leaves the factors displayed below in that order.
\begin{equation}
\begin{array}{c|ccc}
 &\text{singlets}&\text{vectors}&\text{quintet}\\ \hline
 R_c&1/(A^2B^2)&q_1q_2/(A^4B^4)&q_1q_2/(A^2B^2)\\
 L_c&p_0C(C+8)/(A^2B^2)&4(b+1)^2C^2q_3/(A^3B^3)&C/(AB)
\end{array}
\end{equation}
All factors are nonzero. In particular $q_1>3$, $q_2>1$, $q_3>3$ and $p_0>4$. Thus the four-site matrix has rank sixteen. In contrast, a single ordinary point value with one irreducible auxiliary spin $j$ transmits at most one copy each of spins $0,1,2$ from the first two sites, since $\End(V_j)=\bigoplus_{\ell=0}^{2j}V_\ell$. Its rank is at most nine, or at most ten after adding a scalar identity. This explains why a single irreducible fused point value cannot replace the derivative product.

For convergence we need control on all Pauli words, including words ending far from the impurity. Put $c=1-b$ and define the coordinate covectors on $e_{ab}$ by
\begin{align}
 \pi_0&=b\bra{00}+c\sum_a\bra{aa},&
 \pi_a&=c\bra{a0}+b\bra{0a}-\ii c\sum_{kl}\epsilon_{akl}\bra{kl}.
\end{align}
The common kernel $W_{12}$ is invariant by \eqref{eq:localfold}. One basis consists of $z_0=3c e_{00}-b S_0$, the two triplets $b e_{a0}-c e_{0a}$ and $-2e_{a0}+C_a$, and the quintet. The latter is ordered here as $Q_4,Q_5,e_{12}+e_{21},e_{13}+e_{31},e_{23}+e_{32}$. Use this same quintet order after $S_0,B_a,C_a$ in the upper quotient. The finite closing error $e_{00}-r=-c z_0/(xy)$ belongs to $W_{12}$. On the error space $(\C^{16}/U_4)\oplus W_{12}$ let $A^\nu_0$ and $B^\nu_0$ denote the upper and lower diagonal blocks of the normalized homogeneous tensor in \eqref{eq:auxquot}.

The following two metrics give a contraction in the homogeneous bulk. Define $D_0=2b^2-4b+1$, $v=2b^2-6b+3$, $w=2b^2-8b+3$, $t=4b^2-8b+5$ and $G_2=\operatorname{diag}(2,6,2,2,2)$. In the scalar, triplet and quintet ordering above take
\begin{align}
 R_0&=\frac{-4t}{3D_0}\ \oplus\
 \left[\begin{pmatrix}2&v/D_0\\v/D_0&w/(2D_0)\end{pmatrix}\otimes\id_3\right]
 \ \oplus\ G_2^{-1},\nonumber\\
 H_0&=\frac{-12b^2t}{5D_0}\ \oplus\
 \left[\frac25\begin{pmatrix}b^2&-bv/D_0\\-bv/D_0&w/D_0\end{pmatrix}
 \otimes\id_3\right]\ \oplus\ G_2/5 .
\end{align}
The two triplet determinants are $2xy/D_0^2$ and $8b^2xy/(25D_0^2)$. Both metrics are strictly positive. Substituting \eqref{eq:localfold} and multiplying the scalar, triplet and quintet blocks gives
\begin{equation}
 \sum_\nu A^\nu_0 R_0(A^\nu_0)^\dagger=\rho R_0,\qquad
 \sum_\nu (B^\nu_0)^\dagger H_0B^\nu_0=\rho H_0.         \label{eq:metrics}
\end{equation}

These identities also exclude finite support for the dressed XXX charges of Section~\ref{sec:multi}. To see this, regard the whole impurity as a single boundary tensor at $u=z$, $v=z-1$. Its undifferentiated rows are the physical Pauli coefficients of $K_{aB}(z)K_{a'B}(z-1)$ with two auxiliary indices on each side. For the inner spin, $K(z)$ is a nonzero multiple of the singlet projector and $K(z-1)$ is invertible by \eqref{eq:xxxk}. All $R$ factors added at either rapidity are invertible for the real shifts in Theorem~\ref{thm:triangle} and for the imaginary shifts in Section~\ref{sec:more}. Thus the product of the two boundary matrices is nonzero. Some undifferentiated row is nonzero, and \eqref{eq:killtwo} and invariance of $U_4$ imply that it descends to a nonzero row $v$ on $\C^{16}/U_4$. This is the upper component of the corresponding centered derivative row in \eqref{eq:auxquot}. Subtracting a scalar affects only the lower component.

After any $r$ homogeneous sites at least one Pauli word still has a nonzero upper row. Indeed, iteration of the first identity in \eqref{eq:metrics} gives $\sum_w v A_w R_0 A_w^\dagger v^\dagger=\rho^r vR_0v^\dagger>0$, with $A_w$ the product of the $r$ upper blocks along the word. The sixteen two-site closing columns span $\mathcal V$ by the rank calculation above. A row whose two-site continuation contains only the identity word must therefore be proportional to the identity row $\lambda_I$, whose upper component is zero. The surviving row has a nonidentity continuation beyond the $r$ homogeneous spins. Together with \eqref{eq:matchhom} and its boundary extension this establishes exponential localization with unbounded support.

Iterating \eqref{eq:metrics} on the $N-1$ sites to the right of spin~1 bounds squared word sums of either diagonal block by a constant times $\rho^{N-1}$. In the upper-right block exactly one differentiated tensor is inserted. For each insertion, summing over the words on its two sides using the two metrics costs at most $C\rho^{N-2}$ in squared norm. The triangle inequality for the direct sum over Pauli words gives an upper bound $C'N^2\rho^{N-1}$ for the full error. The same bound holds for the difference of consecutive finite-chain values. In the lower component $M^0_0 r/F=r$, whereas $M^a_0 r/F$ lies in $W_{12}$ for $a>0$. The latter follows from its proportionality to $w_a\in W_{12}$. The four increment endpoints therefore all have lower component in $W_{12}$. Taking square roots and summing the resulting $L^2$ bounds from $N$ to infinity proves \eqref{eq:matchhom}.

For clarity, the same calculation gives the scalar inversion identity on the real interval $|u|<1/2$, namely
\begin{equation}
 F(u)^{-(N-1)}t_N(u)t_N(u-1)\ \longrightarrow\ \mathcal C(u;b)\id
 \quad\text{in tracial }L^2.                                  \label{eq:inversion}
\end{equation}
In the bulk set $b_{\rm eff}=1+u$ in $W_{12}$ and keep the physical $b$ in the impurity row. The latter annihilates the three $w_a$, while its scalar contraction with $r$ is $\mathcal C(u;b)$. The kernel metric in \eqref{eq:metrics} stays positive on this interval because $D_0=2u^2-1<0$ and $xy=1-4u^2>0$. Its error estimate is uniform on compact subintervals and remains exponentially small after one derivative, which introduces at most $N$ terms. Differentiating \eqref{eq:inversion} at $u=b-1$, and using crossing and $\mathcal C'(1-b;b)=-C_b$, shows that evaluating the same partial derivative at the crossed zero $u=1-b$ yields the complementary charge $\id-X_H$. At general $u$ the deep-bulk spin-pair coefficient of $t_N'(u)t_N(u-1)/(C_b F(u)^{N-1})$ tends to $\mathcal C(u;b)/(C_bF(u))$. In fact the undifferentiated middle pair $M_0^1M_0^1r_u$ vanishes and the scalar projection of its partial derivative, normalized by $F(u)^2$, is $1/F(u)$, where $r_u=(1+u)((1-u)e_{00}+uS_0)/(1-4u^2)$. Orthogonality of different Pauli bonds explains the resulting extensive squared norm away from the two zeros.

\subsection{Bounds for the projector identity}\label{app:xxxproduct}
The projector proof requires control of a mixed derivative of two transfer matrices. We establish this control from the local tensors, without assuming a bound on the spectrum of the charge. Throughout this subsection the bulk is homogeneous, $z=b-1$, $1/2<b<1$, and $F=F(z)=(1-z^2)^2$ is held fixed when differentiating either transfer argument.

Set $W_3=\operatorname{span}(w_1,w_2,w_3)$. Substitution in \eqref{eq:localfold} gives
\begin{equation}
 M_0^\nu W_3\subset W_3,\qquad
 M_0^\nu\bar r=\delta_{\nu0}F\bar r\pmod{W_3},\qquad
 W_3\subset W_{12}.
 \label{eq:xxxflag}
\end{equation}
Thus, in a basis adapted to $W_3\subset U_4\subset\C^{16}$, the normalized tensors have the block form
\begin{equation}
 \widehat M_0^\nu=F^{-1}M_0^\nu
 =\begin{pmatrix}
 B_{3,0}^\nu&e_0^\nu&g_0^\nu\\
 0&\delta_{\nu0}&f_0^\nu\\
 0&0&A_{12,0}^\nu
 \end{pmatrix}.
 \label{eq:xxxflagblocks}
\end{equation}
The first and last block dimensions are three and twelve. The metric $H_0$ in \eqref{eq:metrics} restricts to a positive metric on $W_3$, while $R_0$ controls the quotient $\C^{16}/U_4$. Iterating these two identities and using equivalence of finite-dimensional norms gives a bound $Cq^k$ for the square root of the sum of squared Frobenius norms of all length-$k$ words in either diagonal block, where $q=\sqrt\rho<1$. The scalar block has word norm one.

A path through the triangular blocks has at most two off-diagonal insertions. For a path joining a contractive block to the scalar block, the word-norm triangle inequality gives a geometric sum bounded by $C\sum_{j\ge0}q^j$. A path passing through all three blocks is bounded by $C\sum_{i,j\ge0}q^{i+j}$. A direct transition between the two contractive blocks costs at most $Cn q^{n-1}$. Each bound is uniform in the word length $n$. Summing the finitely many block paths therefore proves
\begin{equation}
 \left[\sum_{\nu_1,\ldots,\nu_n}
 \big\|\widehat M_{0}^{\nu_1}\cdots
       \widehat M_{0}^{\nu_n}\big\|_{\rm Frob}^2\right]^{1/2}
 \le C.
 \label{eq:xxxwordbound}
\end{equation}
Here the Frobenius norm is on the finite auxiliary space. The Pauli basis is orthonormal in the physical normalized trace, so contraction with fixed boundary rows and endpoints converts this word bound into an $L^2$ bound for the physical operator.

The undifferentiated boundary rows $k^\nu$ annihilate $U_4$ at $z$. Consequently $G_N$ in \eqref{eq:xxxprojectorproducts} propagates only through the contractive quotient block $A_{12,0}^\nu$ and satisfies $\|G_N\|_2\le C\rho^{(N-1)/2}$. For $S_N$, differentiate the product at independent arguments $u,v$ and only then set $(u,v)=(z,z-1)$. There are at most $N^2$ pairs of derivative locations, counting the boundary as one location. The two derivatives may fall on the same tensor. Each resulting term has at most three undifferentiated bulk segments, separated by fixed tensors $F^{-1}\partial_uM$, $F^{-1}\partial_vM$ or $F^{-1}\partial_u\partial_vM$; boundary derivatives are finite rows. Equation~\eqref{eq:xxxwordbound} bounds every such term uniformly in $N$. The triangle inequality gives $\|S_N\|_2\le CN^2$, proving \eqref{eq:xxxproductbounds}.

For completeness, the derivative of the inversion limit can be controlled within the same finite-dimensional spaces. On the fusion line $v=u-1$, use the $u$-dependent vectors and kernel obtained by replacing $b$ by $1+u$ in the bulk formulas, keeping the physical impurity parameter fixed. The boundary row annihilates $W_3(u)$ and contracts with $r(u)$ to $\mathcal C(u;b)$. The closing error $e_{00}-r(u)$ lies in $W_{12}(u)$. Hence the difference in \eqref{eq:inversion} is exactly a contraction of the restricted matrices on $W_{12}(u)$ between smooth left and right endpoints. Differentiating in this moving basis differentiates either endpoint or one of the $N-1$ restricted tensors; it includes the derivatives of the basis itself. The common positive metric bounds each undifferentiated segment. On a compact subinterval of $|u|<1/2$, the derivative error is consequently bounded by $CN\rho_*^{(N-2)/2}$ for some $\rho_*<1$. Differentiation of the normalization $F(u)^{-(N-1)}$ gives precisely the correction term in \eqref{eq:xxxsumlimit}. This proves the derivative limit without any assumption about idempotence.

\section{The isotropic limit of the XYZ boundary mode}\label{app:xxxlimit}
Whether Fendley's anisotropic boundary mode yields a localized conserved operator of the homogeneous XXX chain depends on what is held fixed as the anisotropy vanishes. We first take the isotropic limit on a fixed interval, then examine the normalized half-chain operator, and finally compute the exact decay length governing how its weight spreads into the bulk. We use the restriction $\mathbb E_N$ to spins $1,\ldots,N$ defined in Section~\ref{sec:definition}.

\subsection{Total magnetization on a fixed interval}
Set $X=J_x/J_z$, $Y=J_y/J_z$ and approach $X=Y=1$ from $0<X,Y<1$. For the Hamiltonian
\begin{equation}
 H_N^{\rm XYZ}=J_z\sum_{j=1}^{N-1}
 \big(X\sigma_j^x\sigma_{j+1}^x+Y\sigma_j^y\sigma_{j+1}^y
                       +\sigma_j^z\sigma_{j+1}^z\big),
 \label{eq:xyzlimH}
\end{equation}
Fendley's half-chain mode has the expansion \cite{Fendley}
\begin{align}
 \Psi(X,Y)&=\sum_{b\ge1}(XY)^{b-1}\sigma_b^z
 \sum_{S\ge0}\ \sum_{1\le a_1<\cdots<a_{2S}<b}
                 \prod_{s=1}^S B_{a_{2s-1},a_{2s}},\nonumber\\
 B_{ac}&=Y^{a-c}(1-X^{-2})\sigma_a^x\sigma_c^x
        +X^{a-c}(1-Y^{-2})\sigma_a^y\sigma_c^y .
 \label{eq:xyzlimexpansion}
\end{align}
The empty product is one. For example, its restriction to three sites is
\begin{align}
 \mathbb E_3\Psi={}&\sigma_1^z+XY\sigma_2^z+(XY)^2\sigma_3^z\nonumber\\
 &+Y(X^2-1)\sigma_1^x\sigma_2^x\sigma_3^z
  +X(Y^2-1)\sigma_1^y\sigma_2^y\sigma_3^z .
 \label{eq:xyzlimthree}
\end{align}
This example separates the one-spin terms, which survive the limit, from the paired insertions, which vanish.

For fixed $N$ the restriction $\Psi_N=\mathbb E_N\Psi$ is the finite sum in \eqref{eq:xyzlimexpansion} with $b\le N$. Each term with $S\ge1$ contains a factor tending to zero, while the $S=0$ coefficient tends to one. Taking the limit term by term therefore gives
\begin{equation}
 \lim_{X,Y\to1^-}\Psi_N(X,Y)=M_N^z,
 \qquad M_N^z=\sum_{j=1}^N\sigma_j^z .
 \label{eq:xyzlimmagnetization}
\end{equation}
This is an operator-norm limit in a fixed finite-dimensional space. At the isotropic point each exchange commutes with the sum of the two spins, so $[H_N^{\rm XXX},M_N^z]=0$. However, normalized traces give
\begin{equation}
 \|M_N^z\|_2^2=N,\qquad
 \|M_N^z-M_r^z\|_2^2=N-r\quad (N>r).
 \label{eq:xyzlimextensive}
\end{equation}
The limiting expression is thus a bulk symmetry charge, with equal weight at every site. It has no finite-norm half-chain limit. Normalizing it at finite size gives $M_N^z/\sqrt N$, whose overlap with any fixed local observable vanishes as $N\to\infty$.

\subsection{Loss of normalized weight on fixed intervals}
The half-chain norm, equivalently the trace of Fendley's square identity, is
\begin{equation}
 \|\Psi(X,Y)\|_2^2=\frac1{(1-X^2)(1-Y^2)}.
 \label{eq:xyzlimnorm}
\end{equation}
Define $\Phi(X,Y)=\sqrt{(1-X^2)(1-Y^2)}\,\Psi(X,Y)$, so that $\|\Phi\|_2=1$. Combining \eqref{eq:xyzlimmagnetization} with this normalization gives, for each fixed $N$,
\begin{equation}
 \lim_{X,Y\to1^-}\|\mathbb E_N\Phi\|_2=0,
 \qquad
 \lim_{X,Y\to1^-}\|\Phi-\mathbb E_N\Phi\|_2^2=1.
 \label{eq:xyzlimescape}
\end{equation}
The second identity follows from orthogonality of the conditional expectation. Since finite-support observables are dense in the tracial Hilbert space, the first limit and the uniform norm bound imply $\Phi\rightharpoonup0$ weakly. There is no strong Hilbert-space limit: any such limit would have all local projections zero, whereas the norm remains one. In particular, the normalized mode does not become a nonzero localized XXX operator.

No other scalar normalization with bounded Hilbert--Schmidt norm repairs this limit. If $c(X,Y)\Psi(X,Y)$ has uniformly bounded norm, \eqref{eq:xyzlimnorm} requires
\begin{equation}
 |c(X,Y)|\le C\sqrt{(1-X^2)(1-Y^2)}.
\end{equation}
Its restriction to every fixed interval therefore vanishes as well. Conversely, retaining the nonzero coefficients in \eqref{eq:xyzlimmagnetization} entails a divergent half-chain norm. These conclusions concern scalar rescalings of this XYZ mode, not all possible XXX conserved operators.

\subsection{An exact decay length along the XXZ approach}
We can also calculate how far the normalized weight moves. Take $X=Y=q\in(0,1)$ and put $s=q^2$. Let $w_b$ be the squared norm of all terms in \eqref{eq:xyzlimexpansion} whose rightmost nonidentity is at site $b$, before normalization. Distinct choices of paired sites and their $x$ or $y$ labels give distinct Pauli words, so their squared coefficients add without interference.

To sum these words, set $G(z)=\sum_{b\ge1}w_bz^{b-1}$ and $t=s^2z$. Each unoccupied site before the terminal $\sigma_b^z$ contributes $t$. A pair at separation $d\ge1$ occupies a block of $d+1$ sites and contributes $2(1-s)^2s^{-2-d}t^{d+1}$; the factor two counts its $x$ and $y$ labels. Summing the sequences of these blocks gives
\begin{align}
 G(z)&=\left[1-t-2(1-s)^2s^{-2}
                       \sum_{d\ge1}s^{-d}t^{d+1}\right]^{-1}\nonumber\\
 &=\frac{1-sz}{1-(s+s^2)z+s(-s^2+4s-2)z^2}.
 \label{eq:xyzlimgenerating}
\end{align}
For instance $w_1=1$, $w_2=s^2$ and $w_3=s^4+2s(1-s)^2$, in agreement with \eqref{eq:xyzlimthree}. Evaluation at $z=1$ gives $G(1)=(1-s)^{-2}$, independently recovering \eqref{eq:xyzlimnorm} on this path.

Factorization of the denominator determines both decay rates:
\begin{align}
 \lambda_\pm&=\frac{s+s^2\pm(1-s)\sqrt{s(s+8)}}2,\nonumber\\
 w_b&=A_+\lambda_+^{b-1}+A_-\lambda_-^{b-1},\nonumber\\
 A_+&=\frac{\lambda_+-s}{\lambda_+-\lambda_-},\qquad
 A_-=\frac{s-\lambda_-}{\lambda_+-\lambda_-}.
 \label{eq:xyzlimrates}
\end{align}
Here $0<\lambda_+<1$, $|\lambda_-|<\lambda_+$ and $A_\pm>0$. Summing the shells beyond $N$ gives the exact squared tail of the unit-norm mode,
\begin{equation}
 \|\Phi-\mathbb E_N\Phi\|_2^2
 =(1-s)^2\left(
  \frac{A_+\lambda_+^N}{1-\lambda_+}
 +\frac{A_-\lambda_-^N}{1-\lambda_-}\right).
 \label{eq:xyzlimtail}
\end{equation}
At fixed $s$, the first term fixes the large-distance decay. With $\epsilon=1-s\downarrow0$, direct expansion yields
\begin{equation}
 \lambda_+=1-\frac{\epsilon^2}{3}+O(\epsilon^3),\qquad
 \xi_2:=\frac1{-\log\lambda_+}\sim\frac3{(1-q^2)^2}.
 \label{eq:xyzlimlength}
\end{equation}
The length $\xi_2$ describes the \emph{squared} tail; the norm-tail length in the convention of \eqref{eq:modedef} is $2\xi_2$. Thus the isotropic limit loses localization even though every member at $q<1$ is localized. The bulk limit is taken here at fixed anisotropy before sending $q\to1$; reversing this order gives the extensive operator \eqref{eq:xyzlimmagnetization}.

\section{A longitudinal impurity field in the one-magnon sector}\label{sec:fieldmagnons}

We extend the hopping calculation of Section~\ref{sec:onemagnonreadout} by turning on $h_z$ in the Hamiltonian $H_N(d,h_z)=H_N(d)+h_z \sigma_1^z$ at any $\Delta$. Relative to the all-up vacuum, a down spin at site~1 changes the field energy by $-2h_z$. Thus the first on-site potential shifts by $v=-h_z/J$ in the units of \eqref{eq:xxzmagnonunits}. The one-magnon calculation remains closed under this perturbation, independently of many-body integrability. Eliminating sites $j\ge3$ leaves the energy-dependent two-site matrix
\[
 M(E)=\begin{pmatrix} E-v_1-v&-s\\-s&E-v_2-m(E)\end{pmatrix},
 \qquad m(E)=\tfrac12(E-\sqrt{E^2-4}) ,
\]
where the square root is chosen so that $m(E)\sim1/E$ at infinity. A bound energy is a zero eigenvalue of $M(E)$ outside $[-2,2]$. On each side of the band $m'(E)<0$, so both eigenvalues of $M(E)$ are strictly increasing. Both are positive at $+\infty$ and negative at $-\infty$. Thus the complete counts on the two sides are
\begin{align}
 N_{\rm above}&=n_-\!\begin{pmatrix}2-v_1-v&-s\\-s&1-v_2\end{pmatrix},&
 N_{\rm below}&=n_+\!\begin{pmatrix}-2-v_1-v&-s\\-s&-1-v_2\end{pmatrix}.
 \label{eq:fieldmagnoncount}
\end{align}
Here $n_\pm$ count strictly positive or negative eigenvalues with their indicated sign. Zero eigenvalues are band-edge resonances for $s>0$. For $\Delta=0$, $v_1=v_2=0$ and taking the two determinants recovers \eqref{eq:freefieldcount}. At finite $\Delta$ this is a result for bound levels above the polarized vacuum. It does not establish conservation of their occupations in the full interacting chain.

\end{document}